\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{6109dad9d2d6eeea0d2ca294fa6243c51ba4b6771ead37bcde1fa4475286ffb3}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ceilp}[1]{\lceil #1\rceil_{+}}
\newcommand{\logp}{\log^{+}}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\newcommand{\KL}[2]{D(#1\,\Vert\,#2)}

\newcommand{\Dw}[2]{D_{#1}(#2)}
\newcommand{\lamU}[2]{\lambda_{#1}(#2)}
\newcommand{\Rm}[2]{R_{#1}(#2)}
\newcommand{\minc}[1]{m(#1)}
\newcommand{\Lap}[1]{L_{#1}}
\newcommand{\Sn}[1]{S_{#1}}
\newcommand{\Col}[1]{\Omega_{#1}}
\newcommand{\flaw}[2]{\mu_{#1,#2}}
\newcommand{\plaw}[1]{P_{#1}}
\newcommand{\cond}[2]{#1_{#2}}
\newcommand{\sw}[3]{#1^{#2#3}}
\newcommand{\form}[1]{\mathcal E_{#1}}
\newcommand{\lsc}[2]{\rho(#1,#2)}
\newcommand{\rhoex}[3]{\rho(#1,#2,#3)}
\newcommand{\rhoIP}[1]{\rho_{\mathrm{IP}}(#1)}
\newcommand{\rhoone}[1]{\rho_{1}(#1)}
\newcommand{\CK}[1]{C(#1)}
\newcommand{\aK}[1]{a_{#1}}
\newcommand{\bK}[1]{b_{#1}}
\newcommand{\DK}[1]{D_{#1}}

\newcommand{\unif}[1]{u_{#1}}
\newcommand{\LM}[2]{L_{#1}(#2)}
\newcommand{\WM}[3]{W_{#1}(#2,#3)}
\newcommand{\TM}[3]{T_{#1}(#2,#3)}
\newcommand{\dA}[3]{d_{#1}(#2,#3)}
\newcommand{\CB}[1]{C_{#1}}
\newcommand{\wB}[2]{#1^{#2}}
\newcommand{\whB}[2]{\widehat{#1}^{#2}}
\newcommand{\LSI}[2]{\mathcal L(#1,#2)}

\newcommand{\mainletter}[1]{\addtocounter{theorem}{-1}%
  \renewcommand{\thetheorem}{#1}\renewcommand{\theHtheorem}{main.#1}}

\title{Log-Sobolev constants of exchange chains on weighted graphs with bounded external fields}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Exchange chains with bounded external fields}

\hypersetup{
  pdftitle={Log-Sobolev constants of exchange chains on weighted graphs with bounded external fields},
  pdfauthor={Yifeng Li},
  pdfsubject={Let n particles of s >= 2 colours, each colour present, occupy the vertices of a finite connected weighted graph with weights w(x,y), and let A be a field with values in [1,K]. The exchange chain swaps the colours at x and y at rate w(x,y)/(A(x,sigma(x))A(y,sigma(y))) and is reversible for the law proportional to the product of A(x,sigma(x)) on the colourings with the given counts. Its inverse log-Sobolev constant is comparable, within factors depending only on K, to the maximum over nonempty sets U of at most n/2 vertices of log(n/max(m,|U|)) divided by the least Dirichlet eigenvalue of the Laplacian of w on U, where m is the least colour count. At unit field this answers a question of Salez on the dependence on the composition, up to absolute factors. The log-Sobolev constants of the interchange process and of one random walk with the same rates are comparable within universal factors. The proof uses transport from a random subset of sites and a dimension-independent marginal relative entropy inequality for permutation laws of matrices with entries in [1,K], established also for pinned colouring laws. All constants are explicit. All results are formalised in Lean 4.},
  pdfkeywords={log-Sobolev inequality, exchange process, interchange process, exclusion process, spectral profile, permanent, relative entropy, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $n$ particles of $s\ge2$ colours, each colour present, occupy the vertices of a finite connected
weighted graph with weights $w_{xy}$, and let $1\le A_{xa}\le K$ be a field. The exchange chain swaps
the colours at $x$ and $y$ at rate $w_{xy}/(A_{x,\sigma(x)}A_{y,\sigma(y)})$ and is reversible for the
law proportional to $\prod_xA_{x,\sigma(x)}$ on the colourings with the given counts. We show that the
inverse of its log-Sobolev constant is comparable, within factors depending only on $K$, to
\[
\max_{1\le\card U\le n/2}\frac{\log(n/\max\{m,\card U\})}{\lambda_w(U)},
\]
where $m$ is the least colour count and $\lambda_w(U)$ is the least Dirichlet eigenvalue of the
Laplacian of $w$ on $U$. At unit field this answers Salez's question on the dependence on the
composition, up to absolute factors. The log-Sobolev constants of the interchange process and of one
random walk with the same rates are comparable within universal factors. The proof uses transport from
a random subset of sites and a dimension-independent marginal relative entropy inequality for
permutation laws of matrices with entries in $[1,K]$, which we establish also for pinned colouring laws. All
constants are explicit. All results are formalised in Lean~4.
\end{abstract}

\keywords{log-Sobolev inequality, exchange process, interchange process, exclusion process,
spectral profile, permanent, relative entropy, formal verification}

\section{Introduction}\label{sec:intro}

Let $n$ particles of $s$ colours, $k_a$ of colour $a$, occupy the sites $\nset n$ of a weighted graph,
and let the colours at $x$ and $y$ be exchanged at rate $w_{xy}$. With two colours this is the
exclusion process, with all counts one the interchange process, and with counts $(1,n-1)$ a single
random walk. We characterise the log-Sobolev constant of this chain on an arbitrary connected
weighted graph, up to absolute factors, by a truncated one-particle profile that depends on the counts
only through the least count, uniformly over the number of colours and their counts (\cref{thm:field}
at unit field, in the form of the paragraph after it). We extend the characterisation to fields
$1\le A_{xa}\le K$ on sites and colours, with factors depending only on $K$ (\cref{thm:field}). We
also prove a marginal relative entropy inequality, with a constant independent of the dimension, for
the permutation laws of matrices with entries in $[1,K]$ and for the colouring laws of such fields conditioned on a
pinning (\cref{thm:marginal}).

On the complete graph, with each pair exchanged at rate $1/n$, Salez \cite[Theorem~5,
p.~7]{SalezMultislice} shows that the inverse constant $\tau(\kappa)$ of the multislice with least
part $m$ satisfies $\log(n/m)\le\tau(\kappa)\le(4/\log2)\log(n/m)$. For the transition matrix of
simple random walk on a regular graph $G$ he asks how $\tau(\kappa,G)$ depends on the composition
$\kappa$ \cite[Question~1, p.~10]{SalezMultislice}, and bounds it through the comparison constant
$c(G)$ of the interchange process \cite[Corollary~2, p.~10]{SalezMultislice}.

\paragraph{Main results.} The objects in the statements are defined in \cref{sec:defs} and at the
start of \cref{sec:permanent}: weights,
connectivity, $\Dw wg$, $\lamU wU$, $\Rm mw$ and $\minc k$ in \cref{def:weight}, laws, entropy,
relative entropy and the log-Sobolev constant $\lsc p{\mathcal E}$ in \cref{def:entropy}, the count
class $\Col k$, the field law $\flaw kA$, the exchange constant $\rhoex kAw$, the interchange constant $\rhoIP w$ and the
one-particle constant $\rhoone w$ in \cref{def:field}, and the permutation law $\plaw A$, the
marginals and the conditioned law in \cref{def:marginal}; the conventions on logarithms, division
and $\ceilp t$ are those at the start of \cref{sec:defs}. Put
\[
\CK K=2K^2+16\log K+4,\qquad \aK K=\max(98304K^4,16384K^{12}),\qquad
\bK K=10^{21}\cdot511200^{\ceilp{256K^6\log K}}.
\]

{\mainletter{A}\begin{theorem}\label{thm:field}
Let $K\ge1$ be real, $n,s\in\N$ with $s\ge2$, and $k\colon\nset s\to\N$ with $k_a\ge1$ for every
$a$ and $\sum_ak_a=n$. Let $w$ be a connected weight on $\nset n$ and $A\colon\nset n\times\nset
s\to\R$ with $1\le A_{xa}\le K$ for all $x,a$, and put $m=\minc k$. Then
\[
\Rm mw\,\rhoex kAw\le\aK K\qquad\text{and}\qquad 1\le\bK K\,\Rm mw\,\rhoex kAw.
\]
\end{theorem}}

Under the hypotheses of \cref{thm:field}, $\Rm mw>0$, $\rhoex kAw>0$ and
\[
\Rm mw/\aK K\le1/\rhoex kAw\le\bK K\,\Rm mw .
\]
At unit field, $A_{xa}=1$ for all $x,a$, the same holds with $98304$ and $10^{21}$ in place of $\aK K$
and $\bK K$, in particular for $s=2$ and $k=(r,n-r)$ with $1\le r<n$, where $m=\min(r,n-r)$. If
$k'\colon\nset{s'}\to\N$ also satisfies the hypotheses on $k$, with $\minc{k'}=\minc k$, and $A'$ has
values in $[1,K]$, then $\rhoex kAw\le\aK K\bK K\,\rhoex{k'}{A'}w$ and
$\rhoex{k'}{A'}w\le\aK K\bK K\,\rhoex kAw$; for $k'=k$ and unit field also
$\rhoex kAw\le10^{21}\aK K\,\rhoex k1w$ and $\rhoex k1w\le98304\,\bK K\,\rhoex kAw$. If $\minc k=1$,
the bounds $1/142\le\Rm1w\rhoone w\le1$ of \eqref{eq:walk-profile} give
$\rhoone w/\bK K\le\rhoex kAw\le142\,\aK K\,\rhoone w$.

At unit field \cref{thm:field} thus answers Salez's question up to absolute factors, on every
connected weight and for every number of colours: $1/\rhoex k1w$ lies between fixed multiples of
$\Rm mw$, where $m$ is the least count. The quantity $\Rm mw$ depends on the graph only through the
numbers $\lamU wU$, the least eigenvalues of the principal submatrices $(\Lap w)_{U\times U}$
(\cref{rem:eigenvalue}). For two colours with counts $(r,n-r)$, $m=\min(r,n-r)$; a set $U$ with
$\card U\le m$ enters $\Rm mw$ with the numerator $\log(n/m)$, whatever its size, and a set with
$m<\card U\le n/2$ with $\log(n/\card U)$. The logarithm stops growing at the scale of the rare
colour. Up to universal multiplicative factors, the dependence on the composition enters through its
least part.

For $n\in\N$ let $w_{xy}=1/n$ for $x\ne y$ and $w_{xx}=0$, the complete graph with rates $1/n$. Then
$\lamU wU=1-\card U/n$ for $1\le\card U<n$, and $\log(n/m)\le\Rm mw\le2\log(n/m)$ for $m\ge1$ with
$2m\le n$. The unit path on $\nset n$, with $w_{xy}=1$ for $\abs{x-y}=1$ and $w_{xy}=0$ otherwise,
is a weight, connected for $n\ge1$, and $(\log2/48)\,n^2\le\Rm1w\le(\log2/4)\,n^2$ for $n\ge2$.

In a field the chain exchanging the colours at $x$ and $y$ at rate
$w_{xy}/(A_{x,\sigma(x)}A_{y,\sigma(y)})$ is reversible for $\flaw kA\propto\prod_xA_{x,\sigma(x)}$,
with Dirichlet form $\form A$ (\cref{rem:generator}).

At unit field, when all counts are one, the chain is the interchange process, and the next theorem
compares its constant $\rhoIP w$ with the constant $\rhoone w$ of one particle moving with rates $w$.

{\mainletter{B}\begin{theorem}\label{thm:interchange}
Let $n\ge2$ and let $w$ be a connected weight on $\nset n$. Then
\[
10^{-21}\rhoone w\le\rhoIP w\le\rhoone w .
\]
\end{theorem}}

For $n\ge2$ the upper bound $\rhoIP w\le\rhoone w$ holds for every weight $w$ on $\nset n$,
connected or not, and for $n=2$ every real $\nset2\times\nset2$ matrix $w$ has $\rhoIP w=\rhoone w$.
On the unit path with $n\ge2$, \cref{thm:interchange}, \eqref{eq:walk-profile} and the bounds on $\Rm1w$ above give
$10^{-21}\cdot4/(142\log2\,n^2)\le\rhoIP w\le48/(\log2\,n^2)$.

The third result bounds the cost of observing single coordinates, with a constant that does not
depend on the dimension.

{\mainletter{C}\begin{theorem}\label{thm:marginal}
Let $K\ge1$ be real.
\begin{enumerate}[label=(\roman*)]
\item For every $n\in\N$, every real $\nset n\times\nset n$ matrix $A$ with $1\le A_{ij}\le K$ for
all $i,j$ and every law $\nu$ on $\Sn n$,
\[
\sum_{i\in\nset n}\KL{\nu_i}{(\plaw A)_i}\le\CK K\,\KL\nu{\plaw A}.
\]
\item Let $n,s\in\N$, $k\colon\nset s\to\N$, $A\colon\nset n\times\nset s\to\R$ with
$1\le A_{xa}\le K$ for all $x,a$, $Q\subseteq\nset n$ and $\tau\colon\nset n\to\nset s$, and let
$E=\{\sigma\in\Col k:\sigma(x)=\tau(x)\text{ for }x\in Q\}$ and $\mu=\cond{(\flaw kA)}E$. If
$E\ne\emptyset$, then every law $\nu$ on $\nset s^{\nset n}$ with $\nu(\sigma)=0$ for
$\sigma\notin E$ satisfies
\[
\sum_{x\in\nset n\setminus Q}\KL{\nu_x}{\mu_x}\le\CK K\,\KL\nu\mu .
\]
\end{enumerate}
\end{theorem}}

For $n\le1$ both sides of (i) vanish, for every real $\nset n\times\nset n$ matrix $A$ and every law
$\nu$ on $\Sn n$, and in (ii), when $E$ consists of a single colouring, every such $\nu$ equals $\mu$ and $\KL\nu\mu=0$.

Part (ii) is what the change of field uses; the consequences after its proof in
\cref{sec:permanent} add the sum over all sites and the cost of observing one free site chosen
uniformly.

\paragraph{Comparison with earlier work.} For an irreducible chain on a finite set, Hermon and Peres
\cite[Theorem~1.2]{HermonPeres} prove $\kappa\le t_{\mathrm{LS}}<17\kappa$, where $t_{\mathrm{LS}}$ is
the inverse of the log-Sobolev constant and $1/\kappa$ is the least ratio $\lambda(V)/\abs{\log\pi(V)}$
over connected sets $V$ of stationary mass at most $1/2$, $\lambda(V)$ being the Dirichlet spectral
gap of $V$. Salez's Theorem~5 gives the order $\log(n/m)$ on the complete graph with the factor
$4/\log2$; \cref{thm:field} gives the order $\Rm mw$ on every connected weight with larger absolute
factors, and without the comparison constant $c(G)$ of Salez's Corollary~2. With densities bounded
away from zero, the constant of exclusion is of order one on connected products of graphs with $\ell$
vertices each and unit rates, with factors depending on $\ell$ and the density bound
\cite[Corollary~5, p.~9]{HermonSalezProducts}, and on regular graphs the constant of the coloured
exclusion process is of the order of the spectral gap $\gamma$ of the walk, with factors depending on
the least colour fraction \cite[p.~4, after Corollary~1.3]{ZhuWalks}, a consequence there of
\cite[Theorem~1.1, p.~3]{ZhuWalks}, which bounds the Laplacian of the interchange process on a
connected weighted graph with $N\ge2$ vertices below by $\gamma/(89N)$ times that of the complete
graph with unit rates, in every unitary representation of $\Sn N$. For two colours, symmetric
nonnegative rates with connected support and $1\le k<n$, Zhu \cite[Corollary~6.5, p.~20]{ZhuExclusion}
proves $\lambda\log2/(8\log6\,\log(n^2/[k(n-k)]))\le\alpha_k\le\lambda/2$, with $\lambda$ the spectral
gap of one particle and $\alpha_k$ the constant of exclusion with $k$ particles; the two-colour case
of the paragraph after \cref{thm:field} replaces the global gap by the numbers $\lamU wU$ and holds
within absolute factors for every $1\le r<n$. For the interchange process on the complete graph
Salez \cite[Theorems~1 and~2, p.~5]{SalezMultislice} records $\log n\le\tau(1,\dots,1)\le4\log n$; on a
connected graph of order $N\ge2$ with symmetric nonnegative rates Zhu \cite[Corollary~6.4,
p.~26]{ZhuInterchange} proves $\rho_{\mathrm{IP}}\ge\gamma/(C\log N)$ with a universal $C$, and
$\rho_{\mathrm{IP}}<\gamma/\log N$ on the complete graph with unit rates. \Cref{thm:interchange}
compares $\rhoIP w$ with $\rhoone w$ in place of the gap.

\paragraph{Ideas of the proofs.} The first inequality of \cref{thm:field} is proved in
\cref{sec:tests} by tests on a set $U$. A linear statistic of the rare colour in $U$
(\cref{lem:linear}) detects the scale $\lamU wU$ but loses the logarithm when $U$ and the rare
colour class are both small; a product test built from one level of a function supported in $U$
raises the overlap with the rare colour, its energy and entropy carry the same factor, and the
logarithm of $n/\max(m,\card U)$ remains. The second inequality at unit field rests on the uniform
exchange theorem (\cref{thm:uniform}), proved in \cref{sec:uniform}: the colours of a uniformly random
set of sites are revealed one at a time, and the entropy splits into scalar entropies of conditional
averages to be paid by swap energy. The obstacle is an order of quantifiers. The random set $B$ of
hidden sites is drawn first, the function to be estimated is a conditional average chosen after $B$,
and the estimate must hold in that order. The transport theorem (\cref{prop:transport}), proved in \cref{sec:transport}, bounds
the truncated energy of every nonnegative function chosen after $B$ that is contracting on $B$ for a Euclidean
configuration of the sites, in which squared distances are within the factor $146$ of swap costs
(\cref{prop:embedding}), by a cost that depends only on $B$, and it bounds the mean of this cost over
$B$. At $m=1$ with \cref{lem:walk} the uniform exchange theorem gives the lower bound of
\cref{thm:interchange}, and testing a function of one label gives the upper bound. The field is then
lowered by conditioning (\cref{sec:fields}): given $\sigma$ and fields $A\le A'$, each site $x$ is
kept hidden with probability $A_{x,\sigma(x)}/A'_{x,\sigma(x)}$ and the other colours are revealed,
so that the hidden colours follow the law of the lower field $A$ conditioned on the revealed ones;
the induction is applied to them on the graph obtained by eliminating the revealed sites, whose
expected energy is bounded by that of $w$ (\cref{lem:elimination,prop:energy}).
\Cref{thm:marginal}(ii), proved in \cref{sec:permanent} through an extremal problem for permanents
(\cref{prop:permanent}), pays for the revealed data (\cref{prop:reveal}), and each step lowers the
field bound by a factor close to one at a fixed cost in the constant.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0167}{\texttt{B0167}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:field,thm:interchange,thm:marginal} are the results \texttt{R0418}, \texttt{R0417} and
\texttt{R0419} and which contains the files of batch \texttt{B0118} that it imports, and in the
Lake project \href{https://github.com/yifen9/math/tree/main/papers/P0053/lean}{\texttt{papers/P0053/lean}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Model and truncated one-particle profile}\label{sec:defs}

The natural numbers $\N$ contain $0$, and $\nset n=\{0,\dots,n-1\}$ for $n\in\N$. We use the natural
logarithm on $(0,\infty)$, extended by $\log0=0$ and $\log t=\log\abs t$ for $t<0$, so that $0\log0=0$.
Real division is extended by $t/0=0$. Subtraction in $\N$ is truncated at zero. Infima and suprema in
$\R$ of empty sets, or of sets unbounded in the relevant direction, are zero. For real $t$, $\ceilp t$
is the least natural number at least $t$, so $\ceilp t=0$ for $t\le0$. $\Sn n$ is the group of
permutations of $\nset n$. For a map $\sigma$ defined on $\nset n$ and $x,y\in\nset n$ we write
$\sw\sigma xy=\sigma\circ(x\,y)$, where $(x\,y)$ is the transposition of $x$ and $y$, and
$f^{xy}(\sigma)=f(\sw\sigma xy)$. For a finite set $\Omega$ and $p,h\colon\Omega\to\R$ we write
$ph=\sum_{\omega\in\Omega}p(\omega)h(\omega)$; for a compound argument we use square brackets, as in
$p[(g-c)^2]$ and $p[g^2]$, while $p(\omega)$ is the value at a point. Powers and $h\log h$ are taken
pointwise.

\subsection{Weights and the truncated profile}

\begin{definition}\label{def:weight}
Let $n\in\N$. A \emph{weight} on $\nset n$ is a real $\nset n\times\nset n$ matrix $w$ with
$w_{xy}=w_{yx}$, $w_{xx}=0$ and $w_{xy}\ge0$ for all $x,y$. A real $\nset n\times\nset n$ matrix $w$
is \emph{connected} if the simple graph on $\nset n$ in which distinct $x,y$ are adjacent when
$w_{xy}\ne0$ or $w_{yx}\ne0$ is connected. The \emph{Laplacian} of $w$ is
$\Lap w=\operatorname{diag}(\sum_yw_{xy})_x-w$. For $g\colon\nset n\to\R$, $U\subseteq\nset n$ and
$m\in\N$ put
\[
\Dw wg=\sum_{x<y}w_{xy}(g_x-g_y)^2,\qquad
\lamU wU=\inf\Bigl\{\frac{\Dw wg}{\sum_xg_x^2}: g\ne0,\ g_x=0\text{ for }x\notin U\Bigr\},
\]
\[
\Rm mw=\sup\Bigl\{\frac{\log(n/\max(m,\card U))}{\lamU wU}: U\subseteq\nset n,\
1\le\card U,\ 2\card U\le n\Bigr\}.
\]
For $s\in\N$ and $k\colon\nset s\to\N$, $\minc k=\inf_{a\in\nset s}k_a$, the infimum in $\N$, with
$\minc k=0$ for $s=0$.
\end{definition}

\begin{remark}\label{rem:eigenvalue}
Let $w$ be a weight on $\nset n$. Then $\Dw wg=g\cdot\Lap wg$ for every $g$, so for nonempty
$U\subseteq\nset n$ the quadratic form of $(\Lap w)_{U\times U}$ at $h$ is $\Dw wg$ for the extension
$g$ of $h$ by zero, and $\lamU wU$ is its Rayleigh minimum, the least eigenvalue of
$(\Lap w)_{U\times U}$. For $n\ge2$ and $m\in\N$ the supremum defining $\Rm mw$ is attained, as the
family of sets $U$ in it is finite and nonempty.
\end{remark}

\subsection{Fields, laws and constants}

\begin{definition}\label{def:entropy}
Let $\Omega$ be a finite set. A \emph{law} on $\Omega$ is a map $\nu\colon\Omega\to\R$ with
$\nu\ge0$ and $\sum_\omega\nu(\omega)=1$. For $p,h,\nu,\mu\colon\Omega\to\R$ and
$\mathcal E\colon\R^\Omega\to\R$ put
\[
\Ent_ph=p[h\log h]-(ph)\log(ph),\qquad
\KL\nu\mu=\sum_{\omega}\nu(\omega)\log\frac{\nu(\omega)}{\mu(\omega)},
\]
\[
\lsc p{\mathcal E}=\inf\Bigl\{\frac{\mathcal E(f)}{\Ent_p(f^2)}: f\colon\Omega\to\R,\
\Ent_p(f^2)>0\Bigr\}.
\]
For $n\in\N$ and $B\subseteq\nset n$ let $\unif B(x)=1/\card B$ for $x\in B$ and $\unif B(x)=0$
otherwise, and $u=\unif{\nset n}$.
\end{definition}

If $\nu,\mu$ are laws and $\nu(\omega)=0$ whenever $\mu(\omega)=0$, then $\KL\nu\mu\ge0$. The
expression $\KL\nu\mu$ is used as relative entropy, with this nonnegativity and the logarithmic sum
inequality, only for such pairs.

\begin{definition}\label{def:field}
Let $n,s\in\N$, $k\colon\nset s\to\N$, $A\colon\nset n\times\nset s\to\R$, written $A_{xa}$, and let
$w$ be a real $\nset n\times\nset n$ matrix. The \emph{count class} $\Col k$ is the set of maps
$\sigma\colon\nset n\to\nset s$ with $\card{\{x:\sigma(x)=a\}}=k_a$ for every $a\in\nset s$. The
\emph{field law} is
\[
\flaw kA(\sigma)=\frac{\prod_xA_{x,\sigma(x)}}{\sum_{\tau\in\Col k}\prod_xA_{x,\tau(x)}}
\quad\text{for }\sigma\in\Col k,\qquad \flaw kA(\sigma)=0\quad\text{otherwise}.
\]
For $f\colon\nset s^{\nset n}\to\R$ and $x,y\in\nset n$ put
\[
\dA Axy=\frac12\sum_{\sigma}\flaw kA(\sigma)\frac{(f(\sigma)-f(\sw\sigma xy))^2}
{A_{x,\sigma(x)}A_{y,\sigma(y)}},\qquad
\form A(f)=\sum_{x<y}w_{xy}\,\dA Axy,
\]
where $\sigma$ runs over all maps $\nset n\to\nset s$; the dependence on $f,k,w$ is suppressed. The
\emph{exchange constant} is $\rhoex kAw=\lsc{\flaw kA}{\form A}$, the infimum being over all
$f\colon\nset s^{\nset n}\to\R$. We write $1$ for the unit field $A_{xa}=1$, as in $\flaw k1$
and $\rhoex k1w$, and mark it by the subscript $0$ in $\form0$ and $\dA0xy$. The \emph{interchange constant} is $\rhoIP w=\rhoex k1w$ with $s=n$ and $k_a=1$ for
every $a$, and the \emph{one-particle constant} is $\rhoone w=\lsc u{g\mapsto\Dw wg/n}$.
\end{definition}

\begin{remark}\label{rem:generator}
Let $A_{xa}>0$ for all $x,a$, put $c_{xy}(\sigma)=w_{xy}/(A_{x,\sigma(x)}A_{y,\sigma(y)})$ and
$\mathcal Lf(\sigma)=\sum_{x<y}c_{xy}(\sigma)(f(\sw\sigma xy)-f(\sigma))$. For $x\ne y$ and every
$\sigma$, $\flaw kA(\sigma)c_{xy}(\sigma)=\flaw kA(\sw\sigma xy)c_{xy}(\sw\sigma xy)$, since $\Col k$
is invariant under $\sigma\mapsto\sw\sigma xy$ and on $\Col k$ both sides equal
$w_{xy}\prod_{z\ne x,y}A_{z,\sigma(z)}$ over the normaliser; pairing $\sigma$ with $\sw\sigma xy$ then
gives $\form A(f)=-\sum_\sigma\flaw kA(\sigma)f(\sigma)\mathcal Lf(\sigma)$ for every $f$. If $w$ is a
weight and $\sum_ak_a=n$, this identifies $\form A$ as the Dirichlet form of the exchange chain with
rates $c_{xy}$, reversible for the probability law $\flaw kA$.
\end{remark}

\subsection{Truncated deviations and swap distances}\label{sec:profile}

We first record three facts on a connected weight $w$ on $\nset n$. If $z\in\nset n$, there is $C>0$
with $\sum_xg_x^2\le C\Dw wg$ for every $g\colon\nset n\to\R$ with $g_z=0$: on a path of length
$\ell_x$ from $x$ to $z$ in the graph of $w$ each increment satisfies
$\abs{g_u-g_v}\le(\Lambda\Dw wg)^{1/2}$, as $w_{uv}(g_u-g_v)^2\le\Dw wg$ and
$w_{uv}^{-1}\le\Lambda=\sum_{w_{uv}\ne0}w_{uv}^{-1}$, so $g_x^2\le\ell_x^2\Lambda\Dw wg$, and
$C=1+\Lambda\sum_x\ell_x^2$ will do. Hence $\lamU wU\ge1/C>0$ whenever $U$ contains a site $x_0$ and
misses the site $z$, the point mass at $x_0$ being admissible. Finally let $m\in\N$ with $m\le n$ and
$U\subseteq\nset n$ with $1\le\card U$ and $2\card U\le n$. Then $U$ misses a site, so $\lamU wU>0$,
and as $m,\card U\le n$ the definition of $\Rm mw$ gives $0\le\log(n/\max(m,\card U))\le\Rm mw\lamU wU$;
with $\lamU wU\sum_xg_x^2\le\Dw wg$, every $g$ vanishing off $U$ satisfies
\begin{equation}\label{eq:graph-log}
\log\frac n{\max(m,\card U)}\,\sum_xg_x^2\le\Rm mw\,\Dw wg .
\end{equation}

For a finite set $\Omega$, a law $p$ on $\Omega$,
$g\colon\Omega\to\R$ and real $M,t,a,x$ put $\logp t=\max(0,\log t)$, $\Var_pg=p[(g-pg)^2]$,
$\LM Mt=1+\logp\min(t^2,M)$,
\[
\WM Max=(x-a)^2\LM M{x/a}\ (a\ne0),\qquad \WM M0x=x^2(1+\log M),\qquad
\TM Mpg=\sum_\omega p(\omega)\WM Mb{g(\omega)},
\]
where $b=\sqrt{p[g^2]}$. A function supported on few sites shows the role of the cap: if $M\ge1$,
$g\ge0$ and $g$ vanishes off a set of $u$-mass $q\in(0,1/2]$, then
$\TM Mug\ge u[g^2](1+\min(\log(1/q),\log M))/50$ by \cref{lem:truncated}(iii), so the truncated
energy keeps the logarithm of a small support up to $\log M$, which will be $\log(n/m)$.

\begin{lemma}\label{lem:truncated}
Let $\Omega$ be finite, $p$ a law on $\Omega$, $M\ge1$, $g\colon\Omega\to\R$ and $b=\sqrt{p[g^2]}$.
\begin{enumerate}[label=(\roman*)]
\item $\Var_pg\le p[(g-c)^2]$ for every real $c$, $p[(g-b)^2]\le\TM Mpg$ and $\Var_pg\le\TM Mpg$;
if $g\ge0$ and $a\ge0$ then $\TM Mpg\le18\,p[\WM Ma{g}]$.
\item For $a,x,y\ge0$, $\WM Max\le10\,\WM May+4(1+\log M)(x-y)^2$.
\item If $g\ge0$, $0<q\le1/2$ and $p(\{g>0\})\le q$, then
$b^2\bigl(1+\min(\log(1/q),\log M)\bigr)/50\le\TM Mpg$.
\item If $g\ge0$, $R\ge1$ and $g^2\le Rb^2$ on $\Omega$, then
$\Ent_p(g^2)\le2\,\TM Mpg+4\logp(R/M)\Var_pg$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the following scalar facts, for $M\ge1$. First, $(x-a)^2\le\WM Max\le(1+\log M)(x-a)^2$
for all real $a,x$. Second, $t\mapsto\LM Mt$ is nondecreasing on $[0,\infty)$, $\LM Mt=1$ for
$\abs t\le1$, and $\LM M{ct}\le\LM Mt+2\log c$ for $c\ge1$, $t\ge0$. Third,
$2t\log t\le t^2-1$ for $t\ge1$ and $\log t\le-(1-t)-(1-t)^2/2$ for $0<t\le1$. Fourth, if $g\ge0$,
then $pg\le b$ by Cauchy--Schwarz and, for real $c$,
\[
p[(g-b)^2]=2b(b-pg)\le2(b-pg)(b+pg)=2\Var_pg\le2p[(g-c)^2],\qquad p[(g-b)^2]\le2b^2 .
\]

(i) $p[(g-c)^2]=\Var_pg+(c-pg)^2$, and $p[(g-b)^2]\le\TM Mpg$ by the first fact; take $c=b$ for
$\Var_pg\le\TM Mpg$. For the factor $18$ let $g,a\ge0$. If $b=0$, then $\TM Mpg=(1+\log M)p[g^2]=0$.
Let $b>0$ and first $a\le2b$. Where $g\le4b$, $\LM M{g/b}\le1+\log16$, so
$\WM Mbg\le(1+\log16)(g-b)^2$. Where $g>4b$, $g-b\le2(g-a)$, so $(g-b)^2\le4(g-a)^2$; if $a>0$,
then $g/b\le2g/a$ and $\LM M{g/b}\le\LM M{g/a}+\log4\le(1+\log4)\LM M{g/a}$, and if $a=0$ the first
fact and $0\le g-b\le g$ bound $\WM Mbg$ by $(1+\log M)g^2=\WM M0g$; in both cases $\WM Mbg\le4(1+\log4)\WM Mag$. With
the fourth fact at $c=a$ and the first fact, the two contributions together are at most
\[
\bigl[2(1+\log16)+4(1+\log4)\bigr]\,p[\WM Mag]\le18\,p[\WM Mag].
\]
If $a>2b$, then where $g\le2a$, $\LM M{g/b}\le1+2\log(2a/b)$ and
$\WM Mbg\le(1+2\log(2a/b))(g-b)^2$; where $g>2a$, $(g-b)^2\le4(g-a)^2$, $(g-a)^2\le g^2$ and
$\LM M{g/b}\le\LM M{g/a}+2\log(a/b)$, so $\WM Mbg\le4\WM Mag+8g^2\log(a/b)$. As $p[(g-b)^2]\le2b^2$
and $p[g^2]=b^2$, the sum is at most $4p[\WM Mag]+(2+4\log2+12\log(a/b))b^2$. For $t=a/b\ge2$,
$2+4\log2+12\log t\le7t^2/2$, and $p[(g-a)^2]=b^2-2a\,pg+a^2\ge(a-b)^2\ge a^2/4$; so the second
term is at most $14p[(g-a)^2]\le14p[\WM Mag]$, and the claim follows.

(ii) If $\abs{x-a}\le2\abs{x-y}$, the first fact gives
$\WM Max\le(1+\log M)(x-a)^2\le4(1+\log M)(x-y)^2$. Otherwise $\abs{x-a}<2\abs{y-a}$, so
$(x-a)^2\le4(y-a)^2$. If $a=0$, this is $\WM M0x\le4\WM M0y$. If $a>0$ and $x\le a$, then
$\LM M{x/a}=1$ and $\WM Max=(x-a)^2\le4\WM May$. If $x>a>0$, then $x-a>2\abs{x-y}$ gives $x\le2y$, so
$\LM M{x/a}\le\LM M{y/a}+\log4\le(1+\log4)\LM M{y/a}$ and $\WM Max\le4(1+\log4)\WM May\le10\WM May$.

(iii) If $b=0$ there is nothing to prove; let $b>0$. By Cauchy--Schwarz on $\{g>0\}$,
$(pg)^2\le qb^2$. If $q>1/4$, then $pg\le b/\sqrt2$, so $\TM Mpg\ge p[(g-b)^2]=2b(b-pg)\ge(2-\sqrt2)b^2$,
which exceeds $b^2(1+\log4)/50$, while $\min(\log(1/q),\log M)<\log4$. If $q\le1/4$, the part of
$p[g^2]$ where $g^2<b^2/(2q)$ is at most $q\cdot b^2/(2q)=b^2/2$, so at least half of $p[g^2]$ lies
where $g^2\ge b^2/(2q)\ge2b^2$. There $(g-b)^2\ge(1-1/\sqrt2)^2g^2\ge0.0857g^2$ and, as
$\log(1/q)\ge2\log2$, $2\LM M{g/b}\ge2+2\min(\log(1/q)-\log2,\log M)\ge1+\min(\log(1/q),\log M)$.
Hence $\TM Mpg\ge(b^2/2)\,0.0857\,(1+\min(\log(1/q),\log M))/2$, and $0.0857/4>1/50$.

(iv) If $b=0$, then $g=0$ wherever $p>0$ and the left side vanishes. Let $b>0$. Then
$\Ent_p(g^2)=p[g^2\log(g^2/b^2)-g^2+b^2]$. At $g=0$ the integrand is $b^2\le2(g-b)^2$; at $g>0$, with
$t=g/b$, the third fact gives $t^2\log t^2-t^2+1\le2(t-1)^2(1+\logp t)$, as the differences are at most
$-(t-1)^3/t$ for $t\ge1$ and $-(1-t)^4$ for $0<t\le1$. So the integrand is at
most $2(g-b)^2(1+\logp(g/b))$. As $(g/b)^2\le R$, $1+\logp(g/b)\le\LM M{g/b}+\logp(R/M)$, and
$p[(g-b)^2]\le2\Var_pg$ by the fourth fact, which gives the bound.
\end{proof}

The profile pays for the truncated energy of the walk.

\begin{lemma}\label{lem:walk}
Let $w$ be a connected weight on $\nset n$.
\begin{enumerate}[label=(\roman*)]
\item If $k\in\N$, $1\le k$ and $2k\le n$, then every $g\colon\nset n\to[0,\infty)$ satisfies
$\TM{n/k}ug\le71\,\Rm kw\,\Dw wg/n$.
\item If $n\ge2$, then $\Rm1w>0$ and $\Rm1w\,\rhoone w\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $R=\Rm kw$, $M=n/k\ge2$ and $b=\sqrt{u[g^2]}$, so $nb^2=\sum_xg_x^2$; $R\ge0$; let $b>0$. If
$h\colon\nset n\to\R$ is nonzero and $U=\{h\ne0\}$ has $2\card U\le n$, then
$\log(n/\max(k,\card U))\ge\log2$ and \eqref{eq:graph-log} gives $\log2\sum_xh_x^2\le R\Dw wh$. Take $c$
with $2\card{\{g>c\}}\le n$ and $2\card{\{g<c\}}\le n$. Each nonzero median part $(g-c)_+$, $(c-g)_+$
qualifies, and the same inequality is trivial for a zero part; their squares add up to $(g-c)^2$, and
on every pair $x,y$ their squared increments add up to at most $(g_x-g_y)^2$; hence
$\log2\sum_x(g_x-c)^2\le R\Dw wg$, and $\sum_x(g_x-b)^2\le2\sum_x(g_x-c)^2$ since $\sum_xg_x\le nb$.

For $i\in\N$ let $b_i=2^{i+1}b$, $h_i=\min((g-b_i)_+,b_i)$ and $l_i=\min(\log M,2(i+1)\log2)$. As
$\card{\{g>b_i\}}\,4^{i+1}b^2\le nb^2$, both $2\card{\{h_i\ne0\}}\le n$ and
$\log(n/\max(k,\card{\{h_i\ne0\}}))\ge l_i$, so for nonzero $h_i$ \eqref{eq:graph-log} gives
$l_i\sum_xh_i(x)^2\le R\Dw w{h_i}$, which is trivial for $h_i=0$. If $g_x\le4b$ then
$\WM Mb{g_x}\le(1+\log16)(g_x-b)^2$. If $g_x>4b$, the least $i$ with $g_x\le2^{i+3}b$ has
$g_x>2^{i+2}b$, so $h_i(x)=b_i$, $(g_x-b)^2\le16h_i(x)^2$ and
$\LM M{g_x/b}\le1+\min(\log M,2(i+3)\log2)\le3.73\,l_i$, as $\log M\ge\log2$. On every pair $x,y$ the
increments of the finitely many nonzero $h_i$ have one sign and add up to at most $\abs{g_x-g_y}$, so
$\sum_i\Dw w{h_i}\le\Dw wg$. Summing over $x$,
$n\TM Mug\le\bigl(2(1+\log16)/\log2+16\cdot3.73\bigr)R\Dw wg\le71R\Dw wg$.

(ii) A singleton $U$ misses a site as $n\ge2$, so $\lamU wU>0$ and $\log(n/1)>0$, whence $\Rm1w>0$; a
point indicator has $\Ent_u>0$, so $\rhoone w\ge0$, and we let $\rhoone w>0$. If $g\ne0$ vanishes off
a set $U$ of the family defining $\Rm1w$, $Q=\sum_xg_x^2$ and $S=\{x:g_x\ne0\}$, then $\log t\le t-1$
at $t=Q/(\card Ug_x^2)$ for $x\in S$, multiplied by $g_x^2$ and summed, gives
$\Ent_u(g^2)\ge u[g^2]\log(n/\card U)>0$ as $\card S\le\card U$; by the definition of $\rhoone w$,
$\rhoone w\log(n/\card U)Q\le\Dw wg$, hence $\rhoone w\log(n/\card U)\le\lamU wU$ and every quotient
of $\Rm1w$ is at most $1/\rhoone w$.
\end{proof}
Goel, Montenegro and Tetali \cite[\S4.2]{GMTProfile} note after their Lemma 4.2 that
$\lambda_0(A)\ge\rho\log(1/\pi(A))$, with $\rho$ their log-Sobolev constant, for the eigenvalue with squared-norm denominator, the form of the
inequality $\rhoone w\log(n/\card U)\le\lamU wU$ above; their spectral profile $\Lambda$ has the
variance in its denominator.

For $n\ge2$ and a connected weight $w$ on $\nset n$,
\begin{equation}\label{eq:walk-profile}
1/142\le\Rm1w\,\rhoone w\le1 .
\end{equation}
The upper bound is \cref{lem:walk}(ii). For $g\ge0$, \cref{lem:truncated}(iv) with $p=u$ and $R=M=n$,
admissible as $g_x^2\le n\,u[g^2]$ and $\logp1=0$, and \cref{lem:walk}(i) with $k=1$ give
$\Ent_u(g^2)\le2\TM nug\le142\Rm1w\Dw wg/n$, as $\Rm1w\ge0$. As $\Ent_u(f^2)=\Ent_u(\abs f^2)$,
$\Dw w{\abs f}\le\Dw wf$, $\Rm1w>0$ and a point indicator has $\Ent_u>0$, testing $\abs f$ gives
$1\le142\Rm1w\rhoone w$.

In one revelation the entropy is a sum over coordinates $j$ of entropies of squares $G_j^2$, and one
swap moves all coordinates at once; the exchange form controls $\sum_j(G_{xj}-G_{yj})^2$
by \eqref{eq:uniform-contract}. The sites are therefore placed at points $v_x$ with squared distances comparable to $\dA0xy$.

\begin{proposition}\label{prop:embedding}
Let $n,s\ge1$, $k\colon\nset s\to\N$ with $\sum_ak_a=n$, and $f\colon\nset s^{\nset n}\to\R$.
There are $v_x\in\R^n$, $x\in\nset n$, with $\dA0xy\le\nrm{v_x-v_y}^2\le146\,\dA0xy$ for all $x,y$.
\end{proposition}

\begin{proof}
For $\psi\colon\nset s^{\nset n}\to\mathbb C$ let
$S_\psi(x,y)=\operatorname{Re}\sum_c\overline{\psi(c)}(\psi(c)-\psi(\sw cxy))$. If $a,b$ are weights
with $\Lap a-\Lap b$ positive semidefinite, the tensor comparison proved in batch \texttt{B0118}
(\cite[Corollary~9.2(a), p.~17]{LiComparison}) gives
$\sum_{x,y}b_{xy}S_\psi(x,y)\le146\sum_{x,y}a_{xy}S_\psi(x,y)$. For $\psi=f\ind{\Col k}$, pairing $c$
with $\sw cxy$ in the nonempty swap-invariant $\Col k$, where $\flaw k1=1/\card{\Col k}$, gives
$S_\psi=\card{\Col k}\dA0xy$; so
$\sum b_{xy}\dA0xy\le146\sum a_{xy}\dA0xy$. Fix $o$; the symmetric tables $t$ with zero diagonal
and $((t(x,o)+t(y,o)-t(x,y))/2)_{x,y}$ positive semidefinite are the tables $\nrm{v_x-v_y}^2$ (take a
Gram factorisation) and form a closed convex cone $\mathcal K$ containing $((g_x-g_y)^2)$ for all
$g\colon\nset n\to\R$. If $\mathcal K$ missed the compact box
$\mathcal Q=\{t:\dA0xy\le t(x,y)\le146\dA0xy\}$, strict separation would give
$\phi(t)=\sum l_{xy}t(x,y)$ negative on $\mathcal Q$ and nonnegative on $\mathcal K$. With
$c_{xy}=l_{xy}+l_{yx}$, $a_{xy}=\max(c_{xy},0)$, $b_{xy}=\max(-c_{xy},0)$ off the diagonal, testing
$((g_x-g_y)^2)$ gives $\Dw bg\le\Dw ag$, so $\Lap a-\Lap b$ is positive semidefinite, while
$q=146\dA0xy$ where $c_{xy}>0$ and $q=\dA0xy$ elsewhere has
$2\phi(q)=146\sum a_{xy}\dA0xy-\sum b_{xy}\dA0xy\ge0$, a contradiction.
\end{proof}

For real $M,H$ and $v\colon\nset n\to\R^n$, the triple $(M,v,H)$ satisfies the \emph{truncated
bound} if every finite set $\iota$ and $G\colon\nset n\times\iota\to[0,\infty)$ with
$\sum_j(G_{xj}-G_{yj})^2\le\nrm{v_x-v_y}^2$ for all $x,y$ satisfy
$\sum_{j\in\iota}\TM Mu{G_{\cdot j}}\le H$.

\begin{proposition}\label{prop:extension}
\begin{enumerate}[label=(\roman*)]
\item Let $w$ be a connected weight on $\nset n$, $k\colon\nset s\to\N$ with $1\le m$ and $2m\le n$
for $m=\minc k$, $f\colon\nset s^{\nset n}\to\R$, and $v\colon\nset n\to\R^n$ with
$\nrm{v_x-v_y}^2\le146\,\dA0xy$ for all $x,y$. Then $(n/m,v,10366\,\Rm mw\form0(f)/n)$ satisfies
the truncated bound.
\item Let $E$ be a real inner product space, $v\colon\nset n\to E$, $B\subseteq\nset n$, $\iota$ finite
and $F\colon\nset n\times\iota\to\R$ with $F_{xj}\ge0$ for $x\in B$ and
$\sum_j(F_{xj}-F_{yj})^2\le\nrm{v_x-v_y}^2$ for $x,y\in B$, so that points of $B$ with $v_x=v_y$
have the same prescribed values. Then there is $G\colon\nset n\times\iota\to[0,\infty)$ with
$G_{xj}=F_{xj}$ for $x\in B$ and $\sum_j(G_{xj}-G_{yj})^2\le\nrm{v_x-v_y}^2$ for all $x,y$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Apply \cref{lem:walk}(i) with $k=m$ to each column $G_{\cdot j}\ge0$, and use
$\sum_j\Dw w{G_{\cdot j}}\le\sum_{x<y}w_{xy}\nrm{v_x-v_y}^2\le146\form0(f)$ and $71\cdot146=10366$.
(ii) Extend $F$, a map into $\R^\iota$ on $B$ that does not increase the distances of $v$, one point $x_0$
at a time to such a map $G'$ on all of $\nset n$: on an empty domain put $0$; if $v_{x_0}=v_i$ for a
point $i$ of the current domain, copy $G'_i$; otherwise, with $y_i=G'_i$ and $r_i=\nrm{v_{x_0}-v_i}>0$ on
the current domain, put $G'_{x_0}=z$ for a minimiser $z$ of the continuous coercive function
$\max_i\nrm{z-y_i}^2/r_i^2$, whose minimum $\ell$ is at most $1$: if $\ell>1$, then $z$ lies in the
convex hull of the active $y_i$, since moving from $z$ towards the nearest point of that hull lowers
every active ratio while the others stay below $\ell$, and for $z=\sum\theta_iy_i$ and
$u_i=v_i-v_{x_0}$ the relations $\nrm{y_i-z}^2=\ell r_i^2$, $\nrm{u_i}=r_i$,
$\nrm{y_i-y_j}\le\nrm{u_i-u_j}$ give
$\langle y_i-z,y_j-z\rangle\ge(\ell-1)(r_i^2+r_j^2)/2+\langle u_i,u_j\rangle$, whence, with weights
$\theta_i\theta_j$, $0=\nrm{\sum\theta_i(y_i-z)}^2\ge(\ell-1)\sum\theta_ir_i^2+\nrm{\sum\theta_iu_i}^2>0$.
Then $G=\abs{G'}$ agrees with $F\ge0$ on $B$, and $\abs{\abs\alpha-\abs\beta}\le\abs{\alpha-\beta}$.
\end{proof}
Kirszbraun \cite{Kirszbraun} proved that every Lipschitz map from a subset of $\R^d$ to $\R^{d'}$
extends to $\R^d$ with the same Lipschitz constant.

\section{Upper bound on the exchange constant}\label{sec:tests}

This section proves the first inequality of \cref{thm:field}. Let $s\ge2$ and
$k\colon\nset s\to\N$. There is $a\in\nset s$ with $k_a=\minc k\le k_b$ for every $b$. If
$\sum_bk_b=n$ and $k_a\le k_b$ for every $b$, then $2k_a\le k_a+k_b\le n$ for any $b\ne a$, and if
moreover $k_b\ge1$ for every $b$, then $n\ge2$, as $n\ge s$.
Under the hypotheses of \cref{thm:field} we fix such a colour $a$, so that $k_a=m$, $1\le m$,
$2m\le n$ and $n\ge2$, and a set $U$ with $1\le\card U$ and $2\card U\le n$, and put
$\ell_U=\log(n/\max(m,\card U))$. A test linear in the occupations $\ind{\{\sigma(x)=a\}}$
(\cref{lem:linear}) pays the energy of a function on $U$ against a variance and gives a bound without
the factor $\ell_U$. A product over the sites of colour $a$ of values $1+\sqrt Lh_x$, with $h$ a single
level of a function supported on $U$ (\cref{lem:flat}), changes the occupation weights by the factors
$u_x=(1+\sqrt Lh_x)^2$. A separate exponential-moment estimate for the number of occupied sites in its
support supplies the logarithm $\log L$.

\begin{lemma}\label{lem:linear}
Let $n\ge2$, let $w$ be a weight on $\nset n$, $K\ge1$, $s\in\N$ and $k\colon\nset s\to\N$ with
$\sum_bk_b=n$, let $A\colon\nset n\times\nset s\to\R$ satisfy $1\le A_{xb}\le K$ for all $x,b$, and let
$a\in\nset s$ satisfy $1\le k_a$ and $2k_a\le n$. Then $\rhoex kAw\le16K^8\lamU wU$ for every
$U\subseteq\nset n$ with $1\le\card U$ and $2\card U\le n$.
\end{lemma}

\begin{proof}
As $\sum_bk_b=n$, $\Col k\ne\emptyset$ and $\mu=\flaw kA$ is a law. Let
$I_x=\ind{\{\sigma(x)=a\}}$ and $S_u=\sum_xu_xI_x$. As $\mu(\sigma)\le K^2\mu(\sw\sigma xy)$, summing
$\mu I_x\le K^2\mu I_y$ over $y$ gives $\mu I_x\le K^2k_a/n$. Fix distinct $x,y$. A permutation
supported on at most four sites sends any ordered pair of distinct sites to $(x,y)$; summing the
resulting comparisons over these pairs gives $k_a(n-k_a)\le n^2K^4\mu[I_x(1-I_y)]$. For disjoint pairs
$(p_i,q_i)$ let $\delta_i(\sigma)=S_u(\sigma)-S_u(\sw\sigma{p_i}{q_i})
=(u_{p_i}-u_{q_i})(I_{p_i}-I_{q_i})(\sigma)$
and $r_i(\sigma)=A_{p,\sigma(q)}A_{q,\sigma(p)}/(A_{p,\sigma(p)}A_{q,\sigma(q)}+A_{p,\sigma(q)}
A_{q,\sigma(p)})$ at $(p,q)=(p_i,q_i)$, so $1/(2K^2)\le r_i\le1$. The measure with mass
$\mu(\sigma)r_i(\sigma)$ is invariant under the $i$-th swap. The function $\delta_i$ changes sign,
while $r_j\delta_j$ is unchanged for $j\ne i$. For $\varphi_i=r_i\delta_i$ and real $c$ this gives
$\mu[(S_u-c)\varphi_i]=e_i:=\mu[r_i\delta_i^2]/2\ge\mu[\delta_i^2]/(4K^2)$, $\mu[\varphi_i\varphi_j]=0$
for $i\ne j$ and $\mu[\varphi_i^2]\le2e_i$, so expanding
$0\le\mu[(S_u-c-\sum_i\varphi_i/2)^2]$ yields $\mu[(S_u-c)^2]\ge\sum_i\mu[\delta_i^2]/(8K^2)$.
Averaging over $\pi\in\Sn n$ the pairs $(\pi(2i),\pi(2i+1))$, $i<\lfloor n/2\rfloor$, weights all
ordered pairs of distinct sites equally. With the pair bound in both orientations,
$\sum_{x,y}(u_x-u_y)^2=2n\sum u^2$ when $\sum u=0$, $\lfloor n/2\rfloor\ge(n-1)/2$ and
$n-k_a\ge n/2$,
\begin{equation}\label{eq:tests-variance}
\mu[(S_u-c)^2]\ge\frac{k_a}{8K^6n}\sum_xu_x^2\qquad\text{for }\textstyle\sum_xu_x=0,\ c\in\R.
\end{equation}
Take $u$ with $\sum_xu_x=0$ and $\sum_xu_x^2>0$, and let $f=S_u+\sum_x\abs{u_x}\ge0$ and
$\beta=(\mu[f^2])^{1/2}$. Then \eqref{eq:tests-variance} implies $\mu[(f-\beta)^2]>0$, so $\beta>0$.
Summing $(z-\beta)^2\le z^2\log(z^2/\beta^2)-z^2+\beta^2$ ($z\ge0$) against $\mu$ gives
$\Ent_\mu f^2\ge\mu[(f-\beta)^2]$, so the entropy of $f^2$ is positive and is bounded below by
\eqref{eq:tests-variance}. As $(S_u(\sigma)-S_u(\sw\sigma xy))^2\le(u_x-u_y)^2(I_x+I_y)(\sigma)$ and
$A\ge1$, $\form A(f)\le K^2k_a\Dw wu/n$; hence $\rhoex kAw\le8K^8\Dw wu/\sum u^2$.
Apply this to $u=g-\sum_yg_y/n$ for $g\ne0$ vanishing off $U$: $\Dw wu=\Dw wg$ and
$\sum u^2=\sum g^2-(\sum g)^2/n\ge\sum g^2/2$ by Cauchy--Schwarz on $U$; take the infimum over $g$.
\end{proof}

The second test is built on one level of a function, chosen so that its support and its energy are
controlled together.

\begin{lemma}\label{lem:flat}
Let $w$ be a real $\nset n\times\nset n$ matrix with nonnegative entries, and let
$g\colon\nset n\to[0,\infty)$ be nonzero with $\Dw wg>0$. There is $h\colon\nset n\to[0,1]$ such that
$h_x>0$ implies $g_x>0$, and the set $S=\{x:h_x>0\}$ satisfies $1\le\card S\le64\sum_xh_x^2$ and
$\Dw wh\sum_xg_x^2\le48\,\Dw wg\,\card S$.
\end{lemma}

\begin{proof}
Let $Q=\sum g^2$ and $D=\Dw wg$. Let $c$ be a quarter of the least positive value of $g$,
$\alpha_i=c(2^i-1)$, $t_i=c2^i$, and
$G_i=\min(\max(g,\alpha_i),\alpha_{i+1})-\alpha_i\in[0,t_i]$ for $i<N$, where $\alpha_N\ge\max g$;
let $q_i=\sum G_i^2$ and $b_i=\card{\{G_i>0\}}$. If $g_x>0$, take $j\ge2$ with
$2^j\le g_x/c+1<2^{j+1}$: slab $j-1$ is full at $x$ with $t_{j-1}>g_x/4$, and $G_i(x)>0$ forces
$i\le j$, where $t_j\le g_x+c\le5g_x/4$. Since the increments $G_i(x)-G_i(y)$ have one sign and sum
to $g_x-g_y$,
\[
\textstyle\sum_iq_i\ge Q/16,\qquad \sum_i\Dw w{G_i}\le D,\qquad
\sum_ib_it_i^2\le\frac43\cdot\frac{25}{16}Q=\frac{25}{12}Q,\qquad q_i\le b_it_i^2 .
\]
If no $i$ with $q_i>0$ had both $b_it_i^2\le64q_i$ and $\Dw w{G_i}Q\le48Dq_i$, then
$3072Dq_i<64\Dw w{G_i}Q+48Db_it_i^2$ for each such $i$, and some $q_i$ is positive; summing would give
$192DQ<64DQ+100DQ$. Take such an $i$ and $h=G_i/t_i$. Then $0\le h\le1$, $h>0$ only where $g>0$,
$\card S=b_i\ge1$, $\card S\le64\sum h^2$ and $\Dw whQ\le48D\card S$.
\end{proof}

\begin{proof}[Proof of the first inequality of \cref{thm:field}]
With $a$ and $m=k_a$ as above, write $\mu=\flaw kA$, $\rho=\rhoex kAw$, $I_x=\ind{\{\sigma(x)=a\}}$.
As $\form A\ge0$, $\rho\ge0$, and for $\rho=0$ there is nothing to prove; let $\rho>0$. By the
definition of $\Rm mw$ it suffices to show $\rho\ell_U\le\aK K\lamU wU$ for every $U$ as above.
Such $U$ misses a site $z$, so $\lamU wU>0$ by the facts at the start of \cref{sec:profile}, and
$\ell_U\ge0$. If $\ell_U<1024K^4$, multiplying \cref{lem:linear} by $\ell_U$ gives
$\rho\ell_U\le16384K^{12}\lamU wU$. Let $\ell_U\ge1024K^4$; we show
$\rho\ell_U\le98304K^4\Dw wg/\sum g^2$ for every $g\ne0$ vanishing off $U$.

Replacing $g$ by $\abs g$ keeps $Q=\sum g^2$ and does not increase the energy, so let $g\ge0$. It
vanishes at $z$, so $0<Q\le C\Dw wg$ by the facts at the start of \cref{sec:profile}, and
$D=\Dw wg>0$. Take $h$ as in \cref{lem:flat}. Then $S=\{h>0\}\subseteq U$, $b=\card S\ge1$,
$b\le64\sum h^2$ and $\Dw whQ\le48Db$: one level controls support and energy, so the same $b$ enters
both estimates below.

Put $L=n/\max(b,m)$, $\theta=\log L$ and $r=bm/\max(b,m)$. Then
$\theta\ge\ell_U\ge1024K^4$ as $b\le\card U$, $Lb\le n$, $Lm\le n$ and $mLb/n=r$. Let
$v=1+\sqrt Lh$, $u=v^2$, $F(\sigma)=\prod_{x:\sigma(x)=a}v_x$, $Z=\mu[F^2]\ge1$ and
$M_x=\mu[I_xF^2]$. If $I_x(\sigma)=1$, $I_y(\sigma)=0$, then $F^2(\sw\sigma xy)u_x=F^2(\sigma)u_y$ and
$\mu(\sigma)\le K^2\mu(\sw\sigma xy)$ as in the proof of \cref{lem:linear}.
Substituting $\sigma\mapsto\sw\sigma xy$,
\begin{equation}\label{eq:tests-swap}
u_y\,\mu[I_x(1-I_y)F^2]\le K^2u_x\,\mu[I_y(1-I_x)F^2].
\end{equation}
On $\Col k$, $\sum_yI_y=m$. Summing \eqref{eq:tests-swap} over $y$ with $u\ge1$, and then with $x,y$
exchanged,
\[
(n-m)M_x\le K^2u_xmZ,\qquad u_xm(Z-M_x)\le K^2\Bigl(\sum_yu_y\Bigr)M_x .
\]
As $F(\sw\sigma xy)/F(\sigma)$ is $1$, $v_y/v_x$ or $v_x/v_y$,
$(F(\sigma)-F(\sw\sigma xy))^2\le(v_x-v_y)^2F^2(\sigma)(I_x/u_x+I_y/u_y)(\sigma)$. With denominators
at least $1$, the first bound and $n-m\ge n/2$ (so $M_x\le2K^2mZu_x/n$), and $\Dw wv=L\Dw wh$,
\[
\form A(F)\le2K^2mZ\,\Dw wv/n\le96K^2rZ\,D/Q .
\]
Further $Lh_x^2\le u_x\le2+2Lh_x^2$ and $\sum h^2\le b$, so $\sum_yu_y\le4n$ and $mu_x\le3n$; the
second bound gives $Lh_x^2mZ\le u_xmZ\le8K^2nM_x$, and summing over $S$ with $\sum h^2\ge b/64$,
\[
\textstyle\sum_{x\in S}M_x\ge LbmZ/(512K^2n)=Zr/(512K^2).
\]

For $T,T'\subseteq\nset n$ with $\card T=\card{T'}=t$, a permutation $\pi$ mapping
$T$ onto $T'$ and moving only sites of $T\cup T'$ satisfies $\mu(\sigma\circ\pi)\le K^{2t}\mu(\sigma)$,
so $\mu[\prod_{x\in T}I_x]\le K^{2t}\mu[\prod_{x\in T'}I_x]$. Averaging over $T'$, as
$\sum_{T'}\prod_{x\in T'}I_x=\binom mt$ on $\Col k$ and $\binom mt\le(m/n)^t\binom nt$,
\[
\textstyle\mu\bigl[\prod_{x\in T}I_x\bigr]\le(K^2m/n)^{t}.
\]
Let $N_S=\sum_{x\in S}I_x$. Expanding $e^{\theta N_S}=\prod_{x\in S}(1+(L-1)I_x)$ over subsets
$T\subseteq S$, $\mu[e^{\theta N_S}]\le(1+(L-1)K^2m/n)^b\le\exp(K^2mLb/n)=e^{K^2r}$. For the law
$\nu=\mu F^2/Z$, concavity of the logarithm gives $\nu[\theta N_S]\le\KL\nu\mu+\log\mu[e^{\theta N_S}]$,
and $Z\KL\nu\mu=\Ent_\mu F^2$. Since $\mu[F^2\theta N_S]=\theta\sum_{x\in S}M_x$ and
$ZK^2r\le Zr\theta/(1024K^2)$,
\[
\Ent_\mu F^2\ge\frac{Zr\theta}{512K^2}-ZK^2r\ge\frac{Zr\theta}{1024K^2}>0 .
\]
Hence $\rho\ell_U\le\rho\theta\le\theta\form A(F)/\Ent_\mu F^2\le98304K^4D/Q$, which is the claim.
Taking the infimum over $g$, in both ranges $\rho\ell_U\le\aK K\lamU wU$, so
$\ell_U/\lamU wU\le\aK K/\rho$ for every $U$ as above and $\Rm mw\,\rho\le\aK K$.
\end{proof}

\section{Uniform exchange by entropy revelation}\label{sec:uniform}

This section proves the uniform exchange theorem (\cref{thm:uniform}), which starts the induction of
\cref{sec:field}, and deduces \cref{thm:interchange}. Revealing the sites one at a time in random
order writes the entropy of $f^2$ as a sum of scalar entropies on the hidden set $B$, which the
transport theorem (\cref{prop:transport}), proved in \cref{sec:transport}, pays for on average
over $B$.

\subsection*{The transport theorem}
Throughout, $n\ge2$, $M,H\in\R$ with $1\le M\le n$, $v\colon\nset n\to\R^n$, and
$d(x,y)=\nrm{v_x-v_y}$. Recall from \cref{sec:profile} that $(M,v,H)$ satisfies the truncated bound
when for every finite $\iota$ and $G\colon\nset n\times\iota\to[0,\infty)$ with
$\sum_j(G_{xj}-G_{yj})^2\le d(x,y)^2$ for all $x,y$,
\begin{equation}\label{eq:transport-tb}
\sum_{j\in\iota}\TM Mu{G_j}\le H,\qquad G_j=(G_{xj})_{x\in\nset n}.
\end{equation}
If it does, then
\begin{equation}\label{eq:transport-pair}
\frac1{2n^2}\sum_{x,y}d(x,y)^2\le H,\qquad\text{in particular }H\ge0 .
\end{equation}
Indeed, with $\kappa=\sum_{x,j}\abs{v_{xj}}$ the functions $G_{xj}=v_{xj}+\kappa\ge0$ satisfy
$\sum_j(G_{xj}-G_{yj})^2=d(x,y)^2$, and $\Var_ug=\sum_{x,y}(g_x-g_y)^2/(2n^2)\le\TM Mug$ by
\cref{lem:truncated}(i); summing over $j$ and applying \eqref{eq:transport-tb} gives
\eqref{eq:transport-pair}.

For $1\le k\le n$ and $x\in\nset n$ let $r_k(x)$ be the least radius of a closed ball centred at
$v_x$ that contains $k$ of the points $v_y$, counting multiplicities, that is the least $d(x,y)$ with
$\card{\{z:d(x,z)\le d(x,y)\}}\ge k$. A \emph{cluster map} for $k$ is a map
$c\colon\nset n\to\nset n$ whose fibres $c^{-1}(c(x))$ have at least $k$ elements and whose
\emph{cluster kernel}, $P_{xy}=1/\card{c^{-1}(c(x))}$ if $c(x)=c(y)$ and $P_{xy}=0$ otherwise,
satisfies
\begin{equation}\label{eq:transport-kernel}
\sum_{x,y}P_{xy}\,d(x,y)^2\le36\sum_xr_k(x)^2 .
\end{equation}
A cluster kernel is symmetric and doubly stochastic, with entries at most $1/k$. Cluster maps exist
for every $1\le k\le n$ (\cref{lem:radii}(i)). For each $k$ we fix one, and the plan below, its cost
and \cref{prop:transport} refer to these fixed maps.

The plan moves the source, the uniform law on $B$, onto the capacity, twice the uniform law on
$\nset n$, along random paths $x_0,x_1,\dots,x_J$ in which $x_j$ is uniform on a cluster of at least
$2^{j-1}n/b$ sites containing $x_{j-1}$ and the last step is uniform on $\nset n$. Source and
capacity are matched as far as possible among the paths that agree from step $h$ on, for
$h=0,1,\dots,J$ in turn; a match made at level $h$ costs at most the square of the total length of
the first $h$ steps of the two paths.

Let $1\le b\le n$. For $j\ge1$ put $k_j=\ceilp{2^{j-1}n/b}$, so that $k_j\ge1$, and let $J\ge1$ be
the least $j\ge1$ with $2k_j>n$. Then $2^{J-1}n/b\le n$: this is clear for $J=1$, and for $J>1$ it
follows from $2^{J-1}n/b\le2k_{J-1}\le n$. For $1\le j<J$ let $P_j$ be the kernel of the fixed
cluster map for $k_j$ (note $2k_j\le n$), and let $P_J(x,y)=1/n$. On $\Omega=\nset n^{\{0,\dots,J\}}$
put $p(\omega)=n^{-1}\prod_{j=1}^JP_j(\omega_{j-1},\omega_j)$ and $Q_h=P_1\cdots P_h$, $Q_0=I$. For
$h\in\N$ write $\omega\sim_h\omega'$ if $\omega_i=\omega'_i$ for all $i\ge h$, and for
$g\colon\Omega\to\R$ let $g^{(h)}(\omega)=\sum_{\omega'\sim_h\omega}g(\omega')$ be its sum over the
$h$-block of $\omega$. Given nonnegative $s_0,c_0$ on $\Omega$ put, recursively, with
$m_h=\min(s_h^{(h)},c_h^{(h)})$,
\[
s_{h+1}=s_h\Bigl(1-\frac{m_h}{s_h^{(h)}}\Bigr),\quad
c_{h+1}=c_h\Bigl(1-\frac{m_h}{c_h^{(h)}}\Bigr),\quad
\pi_h(\omega,\omega')=\ind{\omega\sim_h\omega'}\frac{m_h(\omega)\,s_h(\omega)\,c_h(\omega')}
{s_h^{(h)}(\omega)\,c_h^{(h)}(\omega)} .
\]
Thus inside each $h$-block the mass $m_h$ is matched according to the product of the normalised
residual source and capacity; if either residual block mass is zero, then $m_h=0$ and the block
sends no mass. The \emph{plan of} $B\subseteq\nset n$, $\card B=b$, is this recursion for
$s_0(\omega)=(n/b)\ind B(\omega_0)p(\omega)$ and $c_0=2p$, and the \emph{cost} of $B$ is
\[
\CB B=\sum_{h=0}^J\sum_{\omega,\omega'\in\Omega}\pi_h(\omega,\omega')\,d(\omega_0,\omega'_0)^2 .
\]

\begin{theorem}\label{prop:transport}
Let $n\ge2$, $M,H\in\R$ with $1\le M\le n$, let $v\colon\nset n\to\R^n$ be such that $(M,v,H)$
satisfies the truncated bound, let $1\le b\le n$, and let $\CB B$ be the cost of $B$ for the fixed
cluster maps.
\begin{enumerate}[label=(\roman*)]
\item Writing $\E_{\card B=b}$ for the average over the $b$-element subsets $B$ of $\nset n$,
\[
(1+\log M)\,\E_{\card B=b}\CB B\le2556\cdot10^{10}\,(1+\log(2n/b))^2H .
\]
\item For every $B\subseteq\nset n$ with $\card B=b$, every finite set $\iota$ and every
$F\colon\nset n\times\iota\to\R$ with $F\ge0$ and $\sum_j(F_{xj}-F_{yj})^2\le d(x,y)^2$ for all
$x,y\in B$,
\[
\sum_{j\in\iota}\TM M{\unif B}{F_j}\le360H+72(1+\log M)\,\CB B .
\]
\end{enumerate}
\end{theorem}

\subsection*{Uniform exchange}

\begin{theorem}\label{thm:uniform}
Let $s\ge2$, let $k\colon\nset s\to\N$ satisfy $k_a\ge1$ for every $a$ and $\sum_ak_a=n$, let $w$ be
a connected weight on $\nset n$, $m=\minc k$ and $\mu=\flaw k1$. Then every
$f\colon\nset s^{\nset n}\to\R$ satisfies
\begin{equation}\label{eq:uniform-functional}
\Ent_\mu(f^2)\le10^{21}\,\Rm mw\,\form0(f).
\end{equation}
\end{theorem}

\begin{proof}
The law $\mu$ is uniform on $\Col k$, zero elsewhere, and $\mu(\sw\sigma xy)=\mu(\sigma)$. As $s\ge2$,
$n\ge2$; some count equals $m\ge1$ and another is at least $m$, so $2m\le n$. Put $M=n/m\in[1,n]$ and
$H=10366\,\Rm mw\,\form0(f)/n\ge0$. By \cref{prop:embedding} there are $v_x\in\R^n$ with
$\dA0xy\le\nrm{v_x-v_y}^2\le146\,\dA0xy$, and by \cref{prop:extension}(i) $(M,v,H)$ satisfies the
truncated bound; so \eqref{eq:transport-pair} holds.

Outside classes. In this proof $\nu$ denotes a function $\nset s^{\nset n}\to[0,\infty)$ that need
not have total mass one: it is $\mu$ itself or the unnormalised measure $\sigma\mapsto\mu(\sigma)f(\sigma)^2$. Fix the colour
$0\in\nset s$. For $B\subseteq\nset n$ and $\sigma\colon\nset n\to\nset s$ let $\pi_B\sigma$ agree
with $\sigma$ off $B$ and equal $0$ on $B$; the outside class of $\sigma$ is
$\{\sigma':\pi_B\sigma'=\pi_B\sigma\}$. The filling colour encodes the restriction of $\sigma$ to
$\nset n\setminus B$ in the same set $\nset s^{\nset n}$; it carries no information, as $B$ is fixed.
For $\tau\colon\nset n\to\nset s$, $a\in\nset s$, $p=(\tau,a)$ and $x\in\nset n$ put
\[
\nu_B(\tau)=\sum_{\pi_B\sigma=\tau}\nu(\sigma),\qquad
h^\nu_p(x)=\sum_{\pi_B\sigma=\tau,\ \sigma(x)=a}\nu(\sigma),\qquad
r_p=\max\bigl(0,\,k_a-\card{\{z\notin B:\tau(z)=a\}}\bigr),
\]
and let $h_p=h^\nu_p$ and $g_p=\sqrt{h_p}$ for $\nu(\sigma)=\mu(\sigma)f(\sigma)^2$. If $\sigma\in\Col k$ and
$\pi_B\sigma=\tau$, exactly $r_p$ sites $y\in B$ have $\sigma(y)=a$; hence
$\sum_{y\in B}h^\nu_p(y)=r_p\,\nu_B(\tau)$ whenever $\nu$ vanishes off $\Col k$. Revealing $x\in B$
splits each class by the colour at $x$:
$\nu_{B\setminus\{x\}}(\pi_{B\setminus\{x\}}\sigma)=h^\nu_p(x)$ for $p=(\pi_B\sigma,\sigma(x))$. For
instance, if $r_p=1$, then for each $x\in B$ the configurations contributing to $h_p(x)$ have the last
unrevealed copy of $a$ at $x$; the values $h_p(x)$, $x\in B$, are the masses of the $b=\card B$ places
of that copy, and $h_p\le b\,\unif Bh_p$ on $B$.

Step 1 (telescope). Let $\Phi(B)=\sum_\sigma\nu(\sigma)\log(\nu_B(\pi_B\sigma)/\mu_B(\pi_B\sigma))$,
and let $\E_b$ be the average over the $b$-subsets $B$ of $\nset n$. Then
$\Phi(\emptyset)=\mu[f^2\log f^2]$ and $\Phi(\nset n)=\mu[f^2]\log\mu[f^2]$, so
$\Ent_\mu(f^2)=\sum_{b=0}^{n-1}(\E_b\Phi-\E_{b+1}\Phi)$. Each $b$-set arises from $n-b$ sets of size
$b+1$ by deleting a point, and $\binom n{b+1}(b+1)=\binom nb(n-b)$, so
$\E_b\Phi=\E_{b+1}\bigl[\card B^{-1}\sum_{x\in B}\Phi(B\setminus\{x\})\bigr]$. Let $\card B=b\ge1$,
$x\in B$ and $\nu(\sigma)>0$, so that $\mu(\sigma)>0$ and $\sigma\in\Col k$; put $\tau=\pi_B\sigma$ and
$p=(\tau,\sigma(x))$, so that $r_p\ge1$. By the swap invariance of $\mu$, $h^\mu_p(y)$ is the same for
all $y\in B$, so $h^\mu_p(x)=r_p\,\mu_B(\tau)/b$, while $r_p\,\nu_B(\tau)=\sum_{y\in B}h_p(y)$. Hence
the $\sigma$-term of $\Phi(B\setminus\{x\})-\Phi(B)$ is $\nu(\sigma)$ times
\[
\log\frac{h_p(x)}{h^\mu_p(x)}-\log\frac{\nu_B(\tau)}{\mu_B(\tau)}
=\log h_p(x)-\log\Bigl(\frac1b\sum_{y\in B}h_p(y)\Bigr).
\]
Grouping $\sigma$ by $p$ and averaging over $x\in B$ gives $\sum_p\Ent_{\unif B}h_p$, since
$\Ent_{\unif B}h=\frac1b\sum_{x\in B}h(x)(\log h(x)-\log\unif Bh)$. Therefore
\begin{equation}\label{eq:uniform-telescope}
\Ent_\mu(f^2)=\sum_{b=1}^n\E_b\sum_p\Ent_{\unif B}h_p .
\end{equation}

Step 2 (one revelation). Let $\card B=b\ge1$. If $r_p>0$, then
$h_p(x)\le\nu_B(\tau)=b\,\unif B[g_p^2]/r_p$ for every $x$, so $g_p^2\le R\,\unif B[g_p^2]$ with
$R=\max(1,b/r_p)$, and \cref{lem:truncated}(iv) together with $\logp(\max(1,t)/M)\le t/M$ for
$t\ge0$ gives
\begin{equation}\label{eq:uniform-step}
\Ent_{\unif B}h_p\le2\TM M{\unif B}{g_p}+\frac{4b}{r_pM}\Var_{\unif B}g_p .
\end{equation}
For $r_p=0$ both sides vanish on $B$, with the
coefficient $b/(r_pM)$ interpreted as zero.

For $x,y\in B$ the substitution $\sigma\mapsto\sw\sigma xy$ preserves $\mu$ and $\pi_B\sigma$, so
$h_p(x)$ and $h_p(y)$ are the squared weighted norms of $f$ and $f^{xy}$ for the same weights
$\mu(\sigma)\ind{\pi_B\sigma=\tau,\,\sigma(x)=a}$. The reverse triangle inequality and summation
over $p$ give
\begin{equation}\label{eq:uniform-contract}
\sum_p(g_p(x)-g_p(y))^2\le\sum_p\sum_{\pi_B\sigma=\tau,\ \sigma(x)=a}\mu(\sigma)
\bigl(f(\sigma)-f^{xy}(\sigma)\bigr)^2=2\,\dA0xy\le2\nrm{v_x-v_y}^2 .
\end{equation}
Hence $(g_p/\sqrt2)_p$ is nonnegative and satisfies the hypothesis of \cref{prop:transport}(ii) on
$B$, and \cref{prop:transport}(ii), with
$\TM M{\unif B}{g_p}=2\,\TM M{\unif B}{g_p/\sqrt2}$, bounds $\sum_p2\,\TM M{\unif B}{g_p}$ by
$4(360H+72(1+\log M)\CB B)$.

Step 3 (residual variance). Here $\Var_{\unif B}g=\frac1{2b^2}\sum_{x,y\in B}(g(x)-g(y))^2$. Multiply
the termwise form of \eqref{eq:uniform-contract} by $b/(r_pM)$ and sum over $p$. A term with
$\mu(\sigma)(f(\sigma)-f^{xy}(\sigma))^2\ne0$ has $x\ne y$ and $\sigma\in\Col k$; let
$P_\sigma=\{z:\sigma(z)=\sigma(x)\}\setminus\{y\}$. Then $x\in B\cap P_\sigma$, and $B\cap P_\sigma$ lies
among the $r_p$ sites of $B$ coloured $\sigma(x)$, so $b/r_p\le b/\card{B\cap P_\sigma}$. Thus
\[
\sum_p\frac b{r_pM}\Var_{\unif B}g_p\le\frac1{2b^2}\sum_{x,y}\ind{x,y\in B}\sum_\sigma\mu(\sigma)
\bigl(f(\sigma)-f^{xy}(\sigma)\bigr)^2\frac b{\card{B\cap P_\sigma}M}.
\]
For $P\subseteq\nset n$ with $x\in P$ and $y\notin P$,
$\E_b[\ind{x,y\in B}/\card{B\cap P}]\le b/(n\card P)$: the transposition of $x$ and $x'\in P$ shows that
this average is the same for all $x\in P$, and its sum over $x\in P$ is at most
$\Prb_b(y\in B)=b/n$. Moreover $\card{P_\sigma}\ge\max(1,k_{\sigma(x)}-1)\ge m/2$, so
$n=Mm\le2M\card{P_\sigma}$ and $\frac bM\cdot\frac b{n\card{P_\sigma}}\le\frac{2b^2}{n^2}$. Averaging over
$B$, the right-hand side is at most
$\frac1{2b^2}\sum_{x,y}\frac{4b^2}{n^2}\dA0xy\le\frac2{n^2}\sum_{x,y}\nrm{v_x-v_y}^2\le4H$.

Step 4 (sum over sizes). By \eqref{eq:uniform-step}, Steps 2 and 3 and \cref{prop:transport}(i),
\[
\E_b\sum_p\Ent_{\unif B}h_p\le1440H+288(1+\log M)\,\E_b\CB B+16H
\le\bigl(1456+288\cdot2556\cdot10^{10}\,(1+\log(2n/b))^2\bigr)H .
\]
For $t\ge1$ and $z=t^{1/4}\ge1$, $\log(z/2)\le z/2-1$ gives $1+\log(2t)\le2.5z$; with
$1/\sqrt b\le2\sqrt b-2\sqrt{b-1}$ this yields
\[
\sum_{b=1}^n\bigl(1+\log(2n/b)\bigr)^2\le6.25\sqrt n\sum_{b=1}^nb^{-1/2}\le12.5\,n .
\]
Summing over $b$ in \eqref{eq:uniform-telescope} with $nH=10366\,\Rm mw\,\form0(f)$ gives
\eqref{eq:uniform-functional}, as $10366\,(1456+288\cdot2556\cdot10^{10}\cdot12.5)<10^{21}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:interchange}]
Let $s$, $k$, $w$, $m$ and $\mu$ be as in \cref{thm:uniform}. As $k_0,k_1\ge1$ and $\sum_ak_a=n$,
there are $\sigma_0\in\Col k$ and $x,y$ with $\sigma_0(x)=0$, $\sigma_0(y)=1$; then
$\sw{\sigma_0}xy\ne\sigma_0$ lies in $\Col k$, so
$f_0=\ind{\{\sigma_0\}}$ has $\Ent_\mu(f_0^2)=(\log N)/N>0$ with $N=\card{\Col k}\ge2$, and
\eqref{eq:uniform-functional} for $f_0$ together with $\Rm mw\ge0$ gives $\Rm mw>0$. Dividing
\eqref{eq:uniform-functional} by $\Ent_\mu(f^2)>0$ and taking the infimum over this nonempty set of
$f$ gives
\begin{equation}\label{eq:uniform-product}
1\le10^{21}\,\Rm mw\,\rhoex k1w .
\end{equation}

Now let $n\ge2$, let $w$ be a weight on $\nset n$, and take $s=n$ and all counts one, so
that $m=1$. Then $\Col k$ is the set of bijections of $\nset n$ and $\mu$ is the uniform law on it;
identifying $\Col k$ with $\Sn n$ by $\sigma\mapsto\sigma$, $\rhoIP w$ is the infimum of
\[
\frac{1}{2\,n!}\sum_{x<y}w_{xy}\sum_{\pi\in\Sn n}(F(\pi)-F(\pi\circ(x\,y)))^2\Big/\Ent_{p}(F^2)
\]
over $F\colon\Sn n\to\R$ with $\Ent_{p}(F^2)>0$, where $p$ is the uniform law on $\Sn n$, since values
off $\Col k$ enter neither side and functions on $\Col k$ extend by zero.
For the upper bound fix $a_0\in\nset n$ and lift $g\colon\nset n\to\R$ to
$\hat g(\sigma)=\sum_x\ind{\sigma(x)=a_0}g(x)$. On a bijection $\hat g(\sigma)=g(\sigma^{-1}(a_0))$,
so $\phi(\hat g(\sigma))=\sum_x\ind{\sigma(x)=a_0}\phi(g(x))$ for every $\phi\colon\R\to\R$. By swap
invariance $\mu(\{\sigma:\sigma(x)=a_0\})$ does not depend on $x$, hence equals $1/n$, and
$\mu[\phi(\hat g)]=u[\phi(g)]$; in particular $\Ent_\mu(\hat g^2)=\Ent_u(g^2)$. Further
$\hat g(\sw\sigma xy)-\hat g(\sigma)$ is the lift of $g\circ(x\,y)-g$, so for $x\ne y$
$\dA0xy=\frac1{2n}\sum_z\bigl(g(z)-g((x\,y)z)\bigr)^2=(g_x-g_y)^2/n$, and $\form0(\hat g)=\Dw wg/n$. As
$\form0\ge0$, $\rhoIP w\le(\Dw wg/n)/\Ent_u(g^2)$ whenever $\Ent_u(g^2)>0$. The indicator of $a_0$ has
$\Ent_u=(\log n)/n>0$, so the set defining $\rhoone w$ is nonempty, and $\rhoIP w\le\rhoone w$. For
the lower bound let $w$ be connected; \eqref{eq:uniform-product} with $m=1$ gives $1\le10^{21}\Rm1w\,\rhoIP w$, while
\cref{lem:walk} gives $\Rm1w>0$ and $\Rm1w\,\rhoone w\le1$. Hence
$\Rm1w\cdot10^{-21}\rhoone w\le10^{-21}\le\Rm1w\,\rhoIP w$, and cancelling $\Rm1w$ gives
$10^{-21}\rhoone w\le\rhoIP w$.
\end{proof}

\section{Proof of the transport theorem}\label{sec:transport}

This section proves \cref{prop:transport}, with the notation of \cref{sec:uniform}. The proof rests
on random partitions of the sites into cells. Let $1\le k\le n$, $r=r_k$, $\beta\le1$ and let
$\varrho$ be a permutation of $\nset n$. The \emph{ball} of $y$ is $\{z:d(y,z)<\beta r(y)\}$ if
$r(y)>0$ and empty otherwise, and the \emph{cell} $U_y$ is the set of $z$ for which $y$ has the least
$\varrho$-value among the sites whose ball contains $z$. Cells are disjoint and lie in the balls.
The proof of \cref{lem:radii}(ii) averages over random orders $\varrho$ and a random choice of $\beta$.

\begin{lemma}\label{lem:radii}
\begin{enumerate}[label=(\roman*)]
\item For every $1\le k\le n$ there is a cluster map for $k$.
\item Let $M,H\in\R$ with $1\le M\le n$ be such that $(M,v,H)$ satisfies the truncated bound, and let
$2\le k$ with $2k\le n$. Then
\begin{equation}\label{eq:transport-radius}
(1+\log M)\,u[r_k^2]\le1\,638\,400\,(\log(2k))^2H .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $1\le k\le n$ and $r=r_k$. The radius $r(x)$ is attained, fewer than $k$ sites $z$ satisfy
$d(x,z)<r(x)$, $r(y)\le r(x)+d(x,y)$ by the triangle inequality, and $r_1=0$.

(i) Go through the sites in order of increasing $r$ and declare $x$ a centre unless some earlier
centre $c$ has $d(x,c)\le3r(x)$. Distinct centres then satisfy $d(c,c')>3\max(r(c),r(c'))$, and every
other site $x$ has a centre $a(x)$ with $d(x,a(x))\le3r(x)$ and $r(a(x))\le r(x)$. For each centre
$c$ reserve a set $R_c$ of $k$ sites in the closed ball of radius $r(c)$ about $v_c$; a common point of
$R_c$ and $R_{c'}$ would give $d(c,c')\le r(c)+r(c')$, so reservations are disjoint. Map each reserved
point to its centre, every other centre to itself and every other site $x$ to $a(x)$. Every fibre
contains some $R_c$. Moreover $d(x,c(x))\le3r(x)$: this is clear unless $x\in R_c$ and $r(c)>3r(x)$;
then $x$ is not a centre, since $d(x,c)\le r(c)$, and $a(x)\ne c$, since $r(a(x))\le r(x)$, while
$d(a(x),c)\le3r(x)+r(c)<2r(c)$ contradicts the separation of centres. Within a fibre
$d(x,y)\le3r(x)+3r(y)$, so $d(x,y)^2\le18(r(x)^2+r(y)^2)$, and double stochasticity of the cluster
kernel gives \eqref{eq:transport-kernel}.

(ii) Let $L=\log(2k)>1.38$. If $k^2>n$, at least $n-(k-1)\ge n/2$ sites $y$ have $d(x,y)\ge r(x)$, so
$(n/2)r(x)^2\le\sum_yd(x,y)^2$, and \eqref{eq:transport-pair} gives $u[r^2]\le4H$; as $M\le n<k^2$,
$1+\log M\le1+2\log k\le2L^2$.

Let $k^2\le n$, and take cells for $\beta\le1$ and $\varrho$ as above. By the facts above,
$\card{U_y}\le k-1<n$. Let $g_y(z)$ be the distance from $v_z$ to $\{v_w:w\notin U_y\}$; it is
$1$-Lipschitz for $d$ and vanishes off $U_y$. If $z,z'$ lie in one cell, at most one $y$ has
$g_y(z)-g_y(z')\ne0$. Otherwise $g_y(z)\le d(z,z')$ whenever $z\in U_y$, and likewise for $z'$, so
that $\sum_y(g_y(z)-g_y(z'))^2\le d(z,z')\sum_y(g_y(z)+g_y(z'))\le2d(z,z')^2$. Hence
$(g_y/\sqrt2)_y$ is admissible in \eqref{eq:transport-tb}. The support of $g_y$ has $u$-mass at most
$q=(k-1)/n\le1/2$, and $(k-1)^2\le n$, $M\le n$ give $\log M\le2\log(1/q)$. \Cref{lem:truncated}(iii),
applied to $g_y/\sqrt2$, gives $\TM Mu{g_y/\sqrt2}\ge u[g_y^2](1+\log M)/200$, and therefore, for
every $\beta\le1$ and $\varrho$,
\begin{equation}\label{eq:transport-cells}
(1+\log M)\sum_yu[g_y^2]\le200H .
\end{equation}

Let $a=1/(64L)$, $\ell=\lfloor2L\rfloor$, and put $s_i=1/8+4ai$ for $0\le i\le\ell$ and
$\beta_i=s_i+2a$ for $0\le i<\ell$; then $4a\ell\le1/8$, so $\beta_i+2a=s_{i+1}\le s_\ell\le1/4$. Fix
$x$ with $r(x)>0$ and let $N(s)=\{y:r(y)>0,\ d(x,y)<s\,r(y)\}$. For $s\le1/4$ and $y\in N(s)$,
$r(y)\le r(x)+d(x,y)$ gives $d(x,y)<r(x)/3$, so $\card{N(s)}\le k-1$; and $x\in N(s)$ for $s>0$.
Suppose the $\varrho$-first element $y$ of $N(s_{i+1})$ lies in $N(s_i)$, and let $d(x,z)<a\,r(x)$.
Then $r(x)<2r(y)$, so $d(y,z)<s_ir(y)+2a\,r(y)=\beta_ir(y)$; and if the ball of $y'$ (for $\beta_i$)
contains $z$, then $D=d(x,y')<a\,r(x)+\beta_i(r(x)+D)$ forces $D<r(x)/3$, as
$a+\beta_i\le1/4-a<(1-\beta_i)/3$, hence $r(x)<2r(y')$ and $y'\in N(s_{i+1})$, so
$\varrho(y)\le\varrho(y')$. Thus $z\in U_y$, and every $w\notin U_y$ has $d(x,w)\ge a\,r(x)$, so
$g_y(x)\ge a\,r(x)$. For uniform $\varrho$ the first element of a set is uniform on it, so the event
that the first element of $N(s_{i+1})$ belongs to $N(s_i)$ has probability
$\card{N(s_i)}/\card{N(s_{i+1})}$. Consequently the probability that the asserted padding fails is at
most
\[
1-\frac{\card{N(s_i)}}{\card{N(s_{i+1})}}\le\log\card{N(s_{i+1})}-\log\card{N(s_i)}.
\]
These bounds telescope to at most $\log k\le\ell/2$, as $\ell>2L-1$ and $\log2>1/2$. Averaging over
uniform $i<\ell$ and $\varrho$ therefore gives $\E\sum_yg_y(x)^2\ge a^2r(x)^2/2$, also when $r(x)=0$.
Averaging \eqref{eq:transport-cells} yields $(1+\log M)a^2u[r^2]/2\le200H$, which is
\eqref{eq:transport-radius} since $400\cdot64^2=1\,638\,400$.
\end{proof}

The matching plan leaves part of the capacity unused, and the next lemma removes that part from the
cost. For $B\subseteq\nset n$ with $\card B=b$ and $0\le h\le J$ put
\[
D_h(\omega)=\frac nb\sum_{x\in B}Q_h(x,\omega_h),\qquad
p_h(\omega)=\frac1n\prod_{j>h}P_j(\omega_{j-1},\omega_j),
\]
and $E_h=\bigl((D_{h-1}-2)_+p\bigr)^{(h)}$ for $1\le h\le J$.

\begin{lemma}\label{lem:matching}
Let $\Omega$ be a finite set with equivalence relations $\sim_h$, $h\in\N$, such that
$\omega\sim_h\omega'$ implies $\omega\sim_{h+1}\omega'$, let $s_0,c_0\ge0$ on $\Omega$, let $g^{(h)}$ and
$s_h,c_h,m_h,\pi_h$ be given by the formulas of \cref{sec:uniform}, and in (iii) let $\Omega$ and
$\sim_h$ be those of the plan.
\begin{enumerate}[label=(\roman*)]
\item For every $h\in\N$, $s_h^{(h)}-c_h^{(h)}=(s_0-c_0)^{(h)}$.
\item Let $\bar h\in\N$, $\kappa\colon\Omega\times\Omega\to\R$ and $f_i\colon\Omega\to[0,\infty)$ for
$i\in\N$, with $\kappa(\omega,\omega')\le\sum_{i<h}(f_i(\omega)+f_i(\omega'))$ whenever $h\le\bar h$ and
$\omega\sim_h\omega'$. Then
\[
\sum_{h=0}^{\bar h}\sum_{\omega,\omega'}\pi_h(\omega,\omega')\kappa(\omega,\omega')
\le\sum_{i<\bar h}\Bigl(\sum_\omega f_i\,s_{i+1}+\sum_\omega f_i\,(c_{i+1}-c_{\bar h+1})\Bigr).
\]
\item For the plan of $B\subseteq\nset n$ with $\card B=b$ and every $1\le h\le J$,
$c_h-c_{h+1}\le2p\bigl(2E_h/p_h+\ind{D_h>3/2}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $m_h\le s_h^{(h)}$ and $m_h\le c_h^{(h)}$, all $s_h,c_h,\pi_h$ are nonnegative and $c_h\le c_0$.
Since $m_h$, $s_h^{(h)}$ and $c_h^{(h)}$ are constant on $h$-blocks, summing the recursion over an
$h$-block gives $s_{h+1}^{(h)}=s_h^{(h)}-m_h$ and $c_{h+1}^{(h)}=c_h^{(h)}-m_h$, and summing the
definition of $\pi_h$ gives
\[
\sum_{\omega'}\pi_h(\omega,\omega')=s_h(\omega)-s_{h+1}(\omega),\qquad
\sum_\omega\pi_h(\omega,\omega')=c_h(\omega')-c_{h+1}(\omega').
\]

(i) By the first two identities $(s_{h+1}-c_{h+1})^{(h)}=(s_h-c_h)^{(h)}$. An $h'$-block with
$h'\ge h$ is a union of $h$-blocks, so by induction on $h$,
$(s_h-c_h)^{(h')}=(s_0-c_0)^{(h')}$ for all $h'\ge h$; take $h'=h$.

(ii) As $\pi_h(\omega,\omega')=0$ unless $\omega\sim_h\omega'$, and $\pi_h\ge0$, the marginals give
\[
\sum_{\omega,\omega'}\pi_h\kappa\le\sum_{i<h}\Bigl(\sum_\omega f_i\,(s_h-s_{h+1})+
\sum_\omega f_i\,(c_h-c_{h+1})\Bigr)
\]
for $h\le\bar h$. Summing over $h\le\bar h$ and, for fixed $i<\bar h$, over $i<h\le\bar h$, the differences
telescope to $s_{i+1}-s_{\bar h+1}\le s_{i+1}$ and $c_{i+1}-c_{\bar h+1}$, and $f_i\ge0$.

(iii) For $g\colon\nset n\to\R$ and $h\le J$, summing out the coordinates before $h$ gives
\[
\bigl(g(\omega_0)p(\omega)\bigr)^{(h)}=\Bigl(\sum_xg(x)Q_h(x,\omega_h)\Bigr)p_h(\omega).
\]
As the $P_j$ are doubly stochastic, $g=1$ gives $p^{(h)}=p_h$, and the plan of $B$ has
$(s_0-c_0)^{(h)}=(D_h-2)p_h$. With (i) and $s_{h+1}^{(h)}=s_h^{(h)}-m_h$ this gives
\begin{equation}\label{eq:transport-invariant}
s_h^{(h)}-c_h^{(h)}=(D_h-2)p_h,\qquad s_{h+1}^{(h)}=(D_h-2)_+p_h .
\end{equation}
As $D_{h-1}$ and $p_{h-1}$ are constant on $(h-1)$-blocks,
$s_h^{(h-1)}=(D_{h-1}-2)_+p_{h-1}=\bigl((D_{h-1}-2)_+p\bigr)^{(h-1)}$, and summing over the
$(h-1)$-blocks of an $h$-block gives $s_h^{(h)}=E_h$. Now $c_h-c_{h+1}=c_hm_h/c_h^{(h)}$ with
$c_h\le2p$. If $D_h>3/2$ we use $m_h\le c_h^{(h)}$. Otherwise
$c_h^{(h)}=E_h+(2-D_h)p_h\ge p_h/2$ by \eqref{eq:transport-invariant}, and $m_h\le E_h$ gives
$m_h/c_h^{(h)}\le2E_h/p_h$ where $p_h>0$; where $p_h=0$ also $p=0$, as $p\le p^{(h)}$, and both sides
vanish.
\end{proof}

\begin{proof}[Proof of \cref{prop:transport}]
The sampling estimates used in Step~4 are collected in \cref{lem:tails} at the end of the section.

\emph{Step 1: the cost of one level.} Put $\Lambda=\log(2n/b)\ge\log2$. For $1\le j\le J$,
\begin{equation}\label{eq:transport-level}
(1+\log M)\,\frac1n\sum_{y,z}P_j(y,z)\,d(y,z)^2\le58\,982\,400\,(j+\Lambda)^2H .
\end{equation}
For $j<J$ with $k_j\ge2$ use \eqref{eq:transport-kernel}, \cref{lem:radii}(ii) with $k=k_j$ (note
$2k_j\le n$) and $36\cdot1\,638\,400=58\,982\,400$, together with $\log(2k_j)\le j+\Lambda$, which
follows from $k_j<2^{j-1}n/b+1\le2^{j-1}\cdot2n/b$. If $k_j=1$ the right side of
\eqref{eq:transport-kernel} is zero, as $r_1=0$. For $j=J$ the left side equals
$2(1+\log M)\sum_{y,z}d(y,z)^2/(2n^2)\le2(1+\log M)H$ by \eqref{eq:transport-pair}. Here
$b\le2^{J+1}$, for otherwise $k_J<2^{J-1}n/b+1<n/4+1$ and $2k_J>n$ would give
$n<4\le2^{J+1}<b\le n$; hence $\log M\le\log n\le\log b+\Lambda-\log2\le J+\Lambda$, and
$1+\log M\le4(J+\Lambda)^2$ since $J+\Lambda\ge1$.

\emph{Step 2: transport along the plan.} Since $Q_J(x,\cdot)=1/n$, $D_J=1$, so
\eqref{eq:transport-invariant} and $s_{J+1}\ge0$ give $s_{J+1}=0$, and by the marginals in the proof of \cref{lem:matching} the measure $\sum_{h\le J}\pi_h$
has first marginal $s_0$ and second marginal $c_0-c_{J+1}\le c_0$. As $\omega_0$ has law $u$ under $p$,
for $\phi\colon\nset n\to\R$ we get $\sum_\omega\phi(\omega_0)s_0(\omega)=\unif B\phi$ and
$\sum_\omega\phi(\omega_0)c_0(\omega)=2u\phi$. Consequently, if $\psi\ge0$, $C\ge0$ and
$\phi(x)\le10\psi(y)+C\,d(x,y)^2$ for all $x,y$, then
\begin{equation}\label{eq:transport-ineq}
\unif B\phi=\sum_h\sum_{\omega,\omega'}\pi_h(\omega,\omega')\phi(\omega_0)
\le10\sum_{\omega'}\psi(\omega'_0)c_0(\omega')+C\,\CB B=20\,u\psi+C\,\CB B .
\end{equation}
For $i<J$ let $f_i(\omega)=\frac{10}3(i+1)^2d(\omega_i,\omega_{i+1})^2$, and $f_i=0$ for $i\ge J$. If
$\omega\sim_h\omega'$ with $h\le J$, the triangle inequality along both paths, the Cauchy--Schwarz
inequality with $\sum_{i<h}(i+1)^{-2}\le5/3$ (from $(i+1)^{-2}\le(i+\frac12)^{-1}-(i+\frac32)^{-1}$
for $i\ge1$) and $(\alpha+\beta)^2\le2\alpha^2+2\beta^2$ give
$d(\omega_0,\omega'_0)^2\le\sum_{i<h}(f_i(\omega)+f_i(\omega'))$. \Cref{lem:matching}(ii) with $\bar h=J$
and $\kappa(\omega,\omega')=d(\omega_0,\omega'_0)^2$ gives
\begin{equation}\label{eq:transport-cost}
\CB B\le\sum_{i<J}\Bigl(\sum_\omega f_i\,s_{i+1}+\sum_\omega f_i\,(c_{i+1}-c_{J+1})\Bigr).
\end{equation}

\emph{Step 3: the expected cost.} Since $f_i$ and $D_i$ are constant on $i$-blocks,
\eqref{eq:transport-invariant} gives $\sum_\omega f_is_{i+1}=\sum_\omega f_i(D_i-2)_+p$. For the
capacity, $c_{i+1}-c_{J+1}=\sum_{h=i+1}^J(c_h-c_{h+1})$, and \cref{lem:matching}(iii) together with
$c_{i+1}-c_{J+1}\le c_0=2p$ yields
\[
c_{i+1}-c_{J+1}\le2p\min\Bigl(1,\sum_{h=i+1}^J\bigl(2E_h/p_h+\ind{D_h>3/2}\bigr)\Bigr).
\]
Suppose $\E_{\card B=b}[\ind{D_i>3/2}+(D_i-2)_+]\le t_i$ for every path and $0\le i\le J$. For
$p_h(\omega)>0$,
\[
\frac{E_h(\omega)}{p_h(\omega)}=\sum_{\eta\sim_h\omega}\frac{p(\eta)}{p_h(\omega)}\,(D_{h-1}(\eta)-2)_+ .
\]
The weights on the right are independent of $B$ and sum to one, as $p^{(h)}=p_h$. Taking the
expectation over $B$ therefore bounds this expression by $t_{h-1}$; where $p_h(\omega)=0$, also
$E_h(\omega)=0$ and $E_h/p_h=0$. This is how the capacity that is never used drops out of the cost.
Since the average of a minimum is at most the minimum of the averages, \eqref{eq:transport-cost}
gives
\begin{equation}\label{eq:transport-mean}
\E_{\card B=b}\CB B\le\sum_{i<J}p[f_i]\,w_i,\qquad
w_i=t_i+2\min\Bigl(1,\sum_{h=i+1}^J(2t_{h-1}+t_h)\Bigr).
\end{equation}

\emph{Step 4: the weights.} For $0<i<J$ apply \cref{lem:tails}(ii) to $q=Q_i(\cdot,\omega_i)$, a
probability vector whose entries are at most $1/k_i$ because $Q_i=Q_{i-1}P_i$ and $Q_{i-1}$ is
stochastic, with $N=k_i$ and $s=bk_i/n\ge2^{i-1}$; then $(n/b)\sum_{x\in B}q_x=D_i$. For $i=J$ take
$N=n$ and $s=b$. For $i=0$ the expectation is at most $1+\E D_0=2$. So we may take $t_i=6e_i$ with
$e_0=e^{-1/20}$, $e_i=e^{-bk_i/(20n)}$ for $0<i<J$, $e_J=e^{-b/20}$ and $e_i=0$ for $i>J$ (note
$6e^{-1/20}>2$). Then $0\le e_i\le1$, and $e_i\le e^{-(i+3)}$ for $i\ge9$: indeed $2^{i-1}/20\ge i+3$
for $i\ge9$, $bk_i/n\ge2^{i-1}$ for $i<J$, and $b\ge2^{J-1}$ (\cref{sec:uniform}). By
\cref{lem:tails}(iii),
\begin{equation}\label{eq:transport-weights}
\sum_{i<J}(i+1)^4w_i\le130000 .
\end{equation}

\emph{Step 5: proof of (i).} As $(\omega_i,\omega_{i+1})$ has law $n^{-1}P_{i+1}(y,z)$ under $p$,
$p[f_i]=\frac{10}3(i+1)^2n^{-1}\sum_{y,z}P_{i+1}(y,z)d(y,z)^2$. By \eqref{eq:transport-level} with
$j=i+1$ and $i+1+\Lambda\le(i+1)(1+\Lambda)$,
$(1+\log M)p[f_i]\le\frac{10}3\cdot58\,982\,400\,(1+\Lambda)^2(i+1)^4H$. Multiplying
\eqref{eq:transport-mean} by $1+\log M$ and using \eqref{eq:transport-weights} and $H\ge0$ gives (i),
since $\frac{10}3\cdot58\,982\,400\cdot130000=25\,559\,040\,000\,000\le2556\cdot10^{10}$.

\emph{Step 6: proof of (ii).} By \cref{prop:extension}(ii) extend $F$ to $G\ge0$ on
$\nset n\times\iota$ with $G=F$ on $B\times\iota$ and $\sum_j(G_{xj}-G_{yj})^2\le d(x,y)^2$ for all
$x,y$. Let $\alpha_j=(u[G_j^2])^{1/2}$ and $\psi(x)=18\sum_j\WM M{\alpha_j}{G_{xj}}$.
\Cref{lem:truncated}(i), with $a=\alpha_j$, gives
$\TM M{\unif B}{F_j}\le18\,\unif B[\WM M{\alpha_j}{G_j}]$, so the left side of (ii) is at most
$\unif B\psi$. \Cref{lem:truncated}(ii), summed over $j$, gives
$\psi(x)\le10\psi(y)+72(1+\log M)d(x,y)^2$. By \eqref{eq:transport-ineq} with $\phi=\psi$,
$\unif B\psi\le20u\psi+72(1+\log M)\CB B$, and $u\psi=18\sum_j\TM Mu{G_j}\le18H$ by
\eqref{eq:transport-tb}.
\end{proof}

It remains to prove the sampling estimates and the summation of the weights.

\begin{lemma}\label{lem:tails}
\begin{enumerate}[label=(\roman*)]
\item Let $b\le n$. For every $T\subseteq\nset n$, a uniform $b$-element subset $B$ of $\nset n$
contains $T$ with probability at most $(b/n)^{\card T}$.
\item Let $1\le b\le n$, let $q$ be a probability vector on $\nset n$, $N\in\N$ with $Nq_x\le1$ for all
$x$, $s=bN/n\ge1$ and $Y=(n/b)\sum_{x\in B}q_x$. Then
\begin{equation}\label{eq:transport-tail}
\E_{\card B=b}\bigl[\ind{Y>3/2}+(Y-2)_+\bigr]\le2e^{-s/20}.
\end{equation}
\item Let $J\in\N$ and $e_i\in[0,1]$ for $i\in\N$ with $e_i\le e^{-(i+3)}$ for $i\ge9$. Then
\[
\sum_{i<J}(i+1)^4\Bigl(6e_i+2\min\Bigl(1,\sum_{h=i+1}^J(12e_{h-1}+6e_h)\Bigr)\Bigr)\le130000 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\card T>b$, the probability is zero. Otherwise it is
\[
\frac{\binom{n-\card T}{b-\card T}}{\binom nb}=\prod_{j=0}^{\card T-1}\frac{b-j}{n-j}\le(b/n)^{\card T}.
\]

(ii) Put $Z=sY=N\sum_{x\in B}q_x$. For $y\colon\nset n\to[0,\infty)$ expand
$e^{\sum_{x\in B}y_x}=\sum_{T\subseteq B}\prod_{x\in T}(e^{y_x}-1)$; by (i),
$\E e^{\sum_By}\le\prod_x(1+\frac bn(e^{y_x}-1))\le\exp(\frac bn\sum_x(e^{y_x}-1))$. With
$y_x=Nq_x/2$ and the chord bound $e^{\theta/2}-1\le\theta(e^{1/2}-1)$ on $[0,1]$ this gives
$\E e^{Z/2}\le e^{s(e^{1/2}-1)}$. Pointwise $\ind{Y>3/2}\le e^{-3s/4}e^{Z/2}$ and, by
$y_+\le e^{y-1}$, $(Y-2)_+=\frac2s(\frac Z2-s)_+\le\frac2{es}e^{-s}e^{Z/2}$. Now $e^{1/2}<1.7$,
$e>2$ and $s\ge1$ give \eqref{eq:transport-tail}.

(iii) Let $w_i$ be the $i$-th bracket. Then $w_i\le6+2=8$. For $i\ge9$, with
$\varepsilon=e^{-1}<0.3679$, the inner sum is at most
$18\sum_{h>i}\varepsilon^{h+2}\le18\cdot1.5823\,\varepsilon^{i+3}$, so $w_i\le63\,e^{-(i+3)}$. From
$(i+1)^6\le720e^{i+1}$ and $e^{-2}<0.1354$, $(i+1)^4e^{-(i+3)}\le97.5\,(i+1)^{-2}$, and
$\sum_{i\ge9}(i+1)^{-2}\le1/9$. Therefore
\[
\sum_{i<J}(i+1)^4w_i\le8\sum_{j=1}^9j^4+\frac{63\cdot97.5}9\le122664+683\le130000 .
\]
\end{proof}

\section{Permanental and pinned marginal entropy}\label{sec:permanent}

\begin{definition}\label{def:marginal}
Let $n,s\in\N$. For a real $\nset n\times\nset n$ matrix $A$, the \emph{permutation law} is
$\plaw A(\sigma)=\prod_iA_{i,\sigma(i)}/\sum_{\tau\in\Sn n}\prod_iA_{i,\tau(i)}$ for
$\sigma\in\Sn n$. For $\nu\colon\Sn n\to\R$ and $i,j\in\nset n$, and for
$\nu\colon\nset s^{\nset n}\to\R$, $x\in\nset n$ and $a\in\nset s$, the marginals are
\[
\nu_i(j)=\sum_{\sigma(i)=j}\nu(\sigma),\qquad \nu_x(a)=\sum_{\sigma(x)=a}\nu(\sigma).
\]
For a finite set $\Omega$, $\mu\colon\Omega\to\R$ and $E\subseteq\Omega$, the \emph{conditioned law}
is $\cond\mu E(\omega)=\mu(\omega)/\sum_{\omega'\in E}\mu(\omega')$ for $\omega\in E$ and
$\cond\mu E(\omega)=0$ otherwise.
\end{definition}

Observing one row $\sigma(i)$ costs $\KL{\nu_i}{(\plaw A)_i}$, and \cref{thm:marginal}(i) bounds
the sum over rows by a multiple of the cost $\KL\nu{\plaw A}$ of observing $\sigma$. The product test
$h(\sigma)=\prod_iX_{i,\sigma(i)}^{1/\CK K}$ with $X_{ij}=\nu_i(j)/(\plaw A)_i(j)$ reduces this to
\cref{prop:permanent}, proved along a path from $\plaw A$ to the law tilted by a maximiser. For the uniform law $\mu$ on $\Sn n$, Carlen, Lieb and Loss
\cite[(1.4), p.~2]{CLLPermanent} prove the product estimate
$\abs{\int\prod_jf_j(\sigma(j))\,d\mu}\le\prod_j(\int\abs{f_j(\sigma(j))}^2d\mu)^{1/2}$, and Bristiel
and Caputo \cite[(4.13), p.~25]{BCEntropy} prove, in their notation, for $n\ge2$,
$\sum_x\Ent\bigl(\mu(f\mid\sigma_x)\bigr)\le p_c\Ent f$ for $f\ge0$ with $p_c=n\log n/\log(n!)$; at $K=1$ the
constant of \cref{thm:marginal} is $\CK1=6$. For laws on $k$-subsets, Anari, Jain, Koehler, Pham and
Vuong \cite[Theorem~4, p.~5]{AJKPVIndependence} characterise contraction of relative entropy under
the kernel that keeps a uniform member of the subset by an inequality for the generating polynomial.

For a real $\nset n\times\nset n$ matrix $M$ and $i,j\in\nset n$ let $M^{i\to j}$ agree with $M$ off row
$i$ and have row $i$ equal to $M_{ij}$ at column $j$ and $0$ elsewhere. For
$R,S\subseteq\nset n$ with $\card R=\card S$ let $M^{R,S}$ equal $M$ on $R\times S$, $1$ on
$R^c\times S^c$ and $0$ on the two other blocks. For $M>0$, $\plaw{M^{R,S}}$ is carried by the $\sigma$ with $\sigma(R)=S$.
The following estimate bounds how much the row marginals move when the column prescribed to one row
is changed.

\begin{lemma}\label{lem:match}
Let $n\in\N$, let $L$ be real and let $V$ be a real $\nset n\times\nset n$ matrix with $V_{ij}>0$ and
$V_{ij}\le LV_{kl}$ for all $i,j,k,l$. Then for every $i\in\nset n$ and all $j\ne l$ in $\nset n$,
\begin{equation}\label{eq:permanent-switch}
\sum_k\sum_x\abs{(\plaw{V^{i\to j}})_k(x)-(\plaw{V^{i\to l}})_k(x)}\le2+2L^2 .
\end{equation}
\end{lemma}

\begin{proof}
If $n=0$ there is nothing to prove; otherwise $V_{00}\le LV_{00}$ and $V_{00}>0$ give $L\ge1$, which
the base cases below use. For $\card R=\card S$ let $q^{R,S}$ be the table of row marginals of $\plaw{V^{R,S}}$, and put
$\Delta_{R_0}(P,Q)=\sum_{k\in R_0}\sum_x\abs{P_k(x)-Q_k(x)}$; one row of laws contributes at most $2$. For
$r,r'\in R$ and $c,c'\in S$, composing $\sigma$ with the transposition $(r\,r')$, or $(c\,c')$ with
$\sigma$, replaces two factors $V_{r\sigma(r)}V_{r'\sigma(r')}$ by two others, so
\begin{equation}\label{eq:permanent-compare}
q^{R,S}_{r'}(c)\le L^2q^{R,S}_r(c),\qquad q^{R,S}_r(c')\le L^2q^{R,S}_r(c),
\end{equation}
and as $\sum_{r\in R}q^{R,S}_r(c)=1=\sum_{c\in S}q^{R,S}_r(c)$,
\begin{equation}\label{eq:permanent-lower}
1\le\card R\,L^2q^{R,S}_r(c)\quad\text{and}\quad1\le\card S\,L^2q^{R,S}_r(c)\qquad(r\in R,\ c\in S).
\end{equation}
Splitting by the row that receives a fixed column $c\in S$ gives
$q^{R,S}=\sum_{r\in R}q^{R,S}_r(c)P_r$, where $P_r$ is the table of $\plaw{(V^{R,S})^{r\to c}}$, and
$P_r$ coincides on the rows of $R\setminus\{r\}$ with $q^{R\setminus\{r\},S\setminus\{c\}}$; the
same holds with the roles of rows and columns exchanged. Mixtures
$\sum_rp_rP_r$, $\sum_sq_sQ_s$ with laws $p,q$ on a finite set and $\Delta_{R_0}(P_r,Q_r)\le a$,
$\Delta_{R_0}(P_r,Q_s)\le b$ for $r\ne s$, are at distance at most $a\omega+b(1-\omega)$, where
$\omega=\sum_r\min(p_r,q_r)$: couple the common masses diagonally and the residual masses by their
normalised product. In each application below, the two mixing laws are receiving-row or
receiving-column distributions on the same set of size $d$. Each coordinate of either law is at least
$1/(dL^2)$ by \eqref{eq:permanent-lower}. Thus $\omega\ge L^{-2}$.

Consider the assertions: (a) if $\card{R_0}=m=\card{S_0}+1$ and $c_1\ne c_2$ lie
outside $S_0$, then $\Delta_{R_0}(q^{R_0,S_0\cup\{c_1\}},q^{R_0,S_0\cup\{c_2\}})\le2L^2$; (b) if
$\card{R_0}=m$, $\card S=m+1$ and $r_1\ne r_2$ lie outside $R_0$, then
$\Delta_{R_0}(q^{R_0\cup\{r_1\},S},q^{R_0\cup\{r_2\},S})\le2L^2-2$. Each feeds the other: (a) at $m$
uses (b) at $m-2$, and (b) at $m$ uses (a) at $m$; so they are proved together by strong induction
on $m$. For $m=0$, (a) is void and (b) has empty row set. For $m=1$, (a) follows from the distance
bound $2$ for one row. The distinct-row branch in (a) therefore occurs only for $m\ge2$. Having proved
(a) at $m$, we prove (b) at that same $m$. For (a) decompose by the row
receiving $c_1$, resp.\ $c_2$. Equal rows $r$ give $a=2$, as the tables agree off row $r$.
Distinct rows $r\ne s$ cost at most $2$ on each of them, and on $R_1=R_0\setminus\{r,s\}$ the tables
are $q^{R_1\cup\{s\},S_0}$ and $q^{R_1\cup\{r\},S_0}$, so (b) at $m-2$ gives $b=2L^2+2$; hence the
bound $2\omega+(2L^2+2)(1-\omega)\le2L^2$. For (b) decompose by the column receiving $r_1$,
resp.\ $r_2$: on $R_0$ the tables are $q^{R_0,S\setminus\{c\}}$, equal columns cost $0$ and
distinct columns $c\ne c'$ cost at most $2L^2$ by (a) at $m$ with $S_0=S\setminus\{c,c'\}$; hence
the bound $2L^2(1-\omega)\le2L^2-2$. Finally take $R=S=\nset n$, so that $V^{R,S}=V$: paying $2$ on
row $i$ and applying (a) to the other rows with $S_0=\nset n\setminus\{j,l\}$ gives
\eqref{eq:permanent-switch}.
\end{proof}

\begin{proposition}\label{prop:permanent}
Let $n\in\N$, let $K,C$ be real, and let $A$ be a real $\nset n\times\nset n$ matrix with $A_{ij}>0$
and $A_{ij}\le KA_{kl}$ for all $i,j,k,l$. Put $p_{ij}=(\plaw A)_i(j)$ and assume
\[
C>4\qquad\text{and}\qquad 2\bigl(1+(K\exp(8\log K/(C-4)))^2\bigr)<C .
\]
Then every real $\nset n\times\nset n$ matrix $Y$ with $Y_{ij}\ge0$ for all $i,j$ and
$\sum_jp_{ij}Y_{ij}=1$ for every $i$ satisfies
\[
\sum_{\sigma\in\Sn n}\plaw A(\sigma)\prod_{i}Y_{i,\sigma(i)}^{1/C}\le1 .
\]
If $K\ge1$, then $C=\CK K$ satisfies both conditions, and $\CK K\le\DK K=\min(4K^6+4,2K^4+10)$.
\end{proposition}

\begin{proof}
Write $F(Y)$ for the left-hand side and call the matrices $Y$ of the statement feasible. If $n=0$,
$\Sn0$ has one element, the empty product is $1$ and $F(Y)=1$, with no condition on $K$. Let $n\ge1$;
then $A_{00}\le KA_{00}$ with $A_{00}>0$ gives $K\ge1$.

\emph{A positive maximiser.} Each
$p_{ij}>0$, as $(i\,j)$ maps $i$ to $j$. The feasible set is closed and contained in $\prod_{ij}[0,1/p_{ij}]$, and $F$ is continuous, so $F$ has a feasible
maximiser $X$; the matrix of ones is feasible with value $1$, so $F(X)\ge1$. Suppose
$X_{i_0j_0}=0$. Some $\sigma$ contributes positively to $F(X)$, so $X_{k\sigma(k)}>0$ for all $k$ and
$\sigma(i_0)\ne j_0$; let $i'=\sigma^{-1}(j_0)$ and $\sigma'=\sigma\circ(i_0\,i')$, whose term
vanishes. For $0<t\le1/4$ the matrix $(1-t)X+t$ is feasible, and each factor
$((1-t)X_{kb}+t)^{1/C}$ is at least $a\,X_{kb}^{1/C}$ and at least $a\,t^{1/C}$, where
$a=(1-t)^{1/C}\ge1-t$. Its value is thus at least $(1-nt)(F(X)+c\,t^{2/C})$ with
$c=\plaw A(\sigma')\prod_{k\ne i_0,i'}X_{k\sigma(k)}^{1/C}>0$. For $t=s^2$ with
$s=\min(1/(2n+2),c/(4(n+1)(F(X)+1)))$ we have $t^{2/C}\ge s$ as $4/C<1$, $ns\le1/2$ and
$nsF(X)\le c/4$, so the value is at least $F(X)+cs-cs/4-cs/2>F(X)$, a contradiction. Thus $X>0$.

\emph{Stationarity.} Fix $i$ and $v$ with $\sum_bp_{ib}v_b=0$. Adding $\varepsilon v$ to row $i$ of
$X$ keeps feasibility for small $\abs\varepsilon$, and differentiating at the maximum
$\varepsilon=0$ gives $\sum_bN_{ib}v_b/X_{ib}=0$, where $N_{ib}$ is the sum of the terms of $F(X)$
with $\sigma(i)=b$. The choice $v=e_j/p_{ij}-e_l/p_{il}$ shows that $N_{ij}/(p_{ij}X_{ij})$ does not
depend on $j$, and $\sum_bN_{ib}=F(X)$, $\sum_bp_{ib}X_{ib}=1$ give $N_{ib}=F(X)p_{ib}X_{ib}$. The terms
of $F(X)$ are proportional to the weights for $W_{ij}=A_{ij}X_{ij}^{1/C}$, so
\begin{equation}\label{eq:permanent-stat}
p_{ib}X_{ib}=(\plaw W)_i(b).
\end{equation}

\emph{Contraction along a path.} Let $u=\log X$,
$D=\max_{ij}\abs{u_{ij}}$ and $W(t)_{ij}=A_{ij}e^{tu_{ij}/C}$, so $W(0)=A$, $W(1)=W$, and for
$0\le t\le1$ the ratios of entries of $W(t)$ are at most $L=Ke^{2D/C}$. The second inequality of
\eqref{eq:permanent-compare} with $R=S=\nset n$, for $W$ and for $A$, with \eqref{eq:permanent-stat}, gives
$u_{ib}-u_{il}\le2\log L+2\log K=4\log K+4D/C$. As $\sum_lp_{il}X_{il}=1=\sum_lp_{il}$, each row of
$u$ has an entry $\le0$ and one $\ge0$, so $\abs{u_{ib}}\le4\log K+4D/C$; at an entry
attaining $D$ this gives $2D/C\le8\log K/(C-4)$ and $L\le\Lambda=K\exp(8\log K/(C-4))$. Let $Z(t)$
and $Z_{ij}(t)$ be the permanents of $W(t)$ and $W(t)^{i\to j}$, and $M(t)$, $M_{ij}(t)$ the means of
$\sum_ru_{r\sigma(r)}$ under the corresponding laws. Then $(\log Z)'=M/C$, $(\log Z_{ij})'=M_{ij}/C$,
and $M=\sum_l(\plaw{W(t)})_i(l)M_{il}$, while \cref{lem:match} for $W(t)$ gives
$\abs{M_{ij}-M_{il}}\le D(2+2L^2)$. Hence the marginal $Z_{ij}/Z$ has logarithmic derivative at most $D(2+2\Lambda^2)/C$ in absolute value, and the mean value theorem with
\eqref{eq:permanent-stat} gives $\abs{u_{ij}}=\abs{\log(\plaw W)_i(j)-\log p_{ij}}\le
D(2+2\Lambda^2)/C$. As $(2+2\Lambda^2)/C<1$, $D=0$, so $X=1$ and $F(Y)\le F(X)=1$.

\emph{The constant.} Let $K\ge1$, $C=\CK K$ and $x=16\log K/(C-4)$. Then $C-4=2K^2+16\log K>0$,
$\Lambda^2=K^2e^x$ and $1-x=2K^2/(C-4)$, so $e^x(1-x)\le e^xe^{-x}=1$ gives $2K^2e^x\le C-4$ and
$2(1+\Lambda^2)\le C-2<C$. With $t=K-1\ge0$ and $\log K\le t$,
$4K^6+4-C\ge2+4t+58t^2+80t^3+60t^4+24t^5+4t^6\ge0$ and
$2K^4+10-C\ge10(t-3/5)^2+12/5+8t^3+2t^4>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:marginal}]
For laws $\nu,\mu$ on a finite set and $h\ge0$ with $h,\mu>0$ wherever $\nu>0$,
\begin{equation}\label{eq:permanent-dv}
\textstyle\sum_\omega\nu(\omega)\log h(\omega)\le\KL\nu\mu+\log(\mu h),
\end{equation}
since $\mu'(\omega)=\mu(\omega)h(\omega)/(\mu h)$ defines a law positive wherever $\nu$ is and
$\KL\nu{\mu'}\ge0$. Here $a\log(a/b)\ge a-b$ is used for $a,b\ge0$ with $a>0$ implying $b>0$, with
the term at $a=0$ evaluated separately.

(i) Let $\mu=\plaw A$; then $A>0$, $A_{ij}\le KA_{kl}$ and $p_{ij}=\mu_i(j)>0$. By \cref{prop:permanent} with $C=\CK K$, every $X\ge0$ with
$\sum_jp_{ij}X_{ij}=1$ for all $i$ satisfies $\sum_\sigma\mu(\sigma)\prod_iX_{i,\sigma(i)}^{1/\CK K}\le1$.
Take $X_{ij}=\nu_i(j)/p_{ij}$, which is of this kind, and
$h(\sigma)=\prod_iX_{i,\sigma(i)}^{1/\CK K}$. If $\nu(\sigma)>0$ then
$\nu_i(\sigma(i))\ge\nu(\sigma)>0$, so $h(\sigma)>0$. Since
$\sum_\sigma\nu(\sigma)\log X_{i,\sigma(i)}=\sum_j\nu_i(j)\log(\nu_i(j)/p_{ij})=\KL{\nu_i}{\mu_i}$,
\eqref{eq:permanent-dv} and $\log(\mu h)\le0$ give
$\sum_i\KL{\nu_i}{\mu_i}/\CK K\le\KL\nu\mu$.

(ii) Since $E\ne\emptyset$, we have $\sum_ak_a=n$, $\mu$ is a law, and $\mu(\sigma)>0$ exactly when
$\sigma\in E$, as every product $\prod_xA_{x,\sigma(x)}$ is positive.
First let $Q=\emptyset$, so that $E=\Col k$ and $\mu=\flaw kA$; we prove
$\sum_x\KL{\nu_x}{\mu_x}\le\CK K\KL\nu\mu$. Fix
$\theta\in\Col k$ and let $G=\{\pi\in\Sn n:\theta\circ\pi=\theta\}$. For $\sigma\in\Col k$,
$\{\pi:\theta\circ\pi=\sigma\}=G\pi_0$ for some $\pi_0$; hence
$\sum_\pi g(\theta\circ\pi)=\card G\sum_{\sigma\in\Col k}g(\sigma)$ for every $g$. Put
$\tilde\nu(\pi)=\nu(\theta\circ\pi)/\card G$, a law on $\Sn n$, define $\tilde\mu$ likewise, and $A^\theta_{xy}=A_{x,\theta(y)}$,
with entries in $[1,K]$. Then $\plaw{A^\theta}=\tilde\mu$, and $\KL{\tilde\nu}{\tilde\mu}=\KL\nu\mu$
because $\card G$ cancels inside the logarithm. For $\theta(y)=\theta(y')$, $\pi\mapsto(y\,y')\circ\pi$ preserves $\theta\circ\pi$, so the $k_a$
columns of colour $a$ carry equal masses in $\tilde\nu_x$, of total $\nu_x(a)$. Hence $\tilde\nu_x(y)=\nu_x(\theta(y))/k_{\theta(y)}$, likewise for $\tilde\mu$, and grouping the
columns by colour gives $\KL{\tilde\nu_x}{\tilde\mu_x}=\KL{\nu_x}{\mu_x}$, a colour with $k_a=0$
having $\nu_x(a)=0$. Now (i) for $A^\theta$ and $\tilde\nu$ gives the claim.

In general, let $b=\card{\nset n\setminus Q}$, fix a bijection $e\colon\nset b\to\nset n\setminus Q$,
put $k'_a=k_a-\card{\{x\in Q:\tau(x)=a\}}$, exact as $E\ne\emptyset$, and
$A'_{ia}=A_{e(i),a}$. The map $\varepsilon$ sending $\sigma'\colon\nset b\to\nset s$ to the map equal
to $\tau$ on $Q$ and to $\sigma'\circ e^{-1}$ off $Q$ is injective, is inverse to restriction on $E$, and
$\varepsilon(\sigma')\in E$ exactly when $\sigma'\in\Col{k'}$. Since
$\prod_xA_{x,\varepsilon(\sigma')(x)}=\prod_{x\in Q}A_{x,\tau(x)}\prod_iA'_{i,\sigma'(i)}$, the common
positive pinned factor cancels and $\mu(\varepsilon(\sigma'))=\flaw{k'}{A'}(\sigma')$ for
$\mu=\cond{(\flaw kA)}E$. The law $\nu'=\nu\circ\varepsilon$ vanishes off $\Col{k'}$, and as $\nu,\mu$
vanish off $E=\varepsilon(\Col{k'})$ we get $\nu'_i=\nu_{e(i)}$, $(\flaw{k'}{A'})_i=\mu_{e(i)}$ and
$\KL{\nu'}{\flaw{k'}{A'}}=\KL\nu\mu$. Apply the first case to $k',A',\nu'$, with $\Col{k'}\ne\emptyset$ as $E\ne\emptyset$.
\end{proof}

Three consequences of \cref{thm:marginal}(ii) follow. In its situation the sum may run over all
sites: for $x\in Q$ both $\nu_x$ and $\mu_x$ are the point mass at $\tau(x)$, as $\nu,\mu$ vanish off
$E$, so these terms vanish and $\sum_{x\in\nset n}\KL{\nu_x}{\mu_x}\le\CK K\,\KL\nu\mu$. If
$\sum_ak_a=n$, then $\Col k\ne\emptyset$, and taking $Q=\emptyset$ and any $\tau\in\Col k$ gives
$E=\Col k$ and $\mu=\flaw kA$, so every
law $\nu$ on $\nset s^{\nset n}$ vanishing off $\Col k$ satisfies
$\sum_{x\in\nset n}\KL{\nu_x}{(\flaw kA)_x}\le\CK K\,\KL\nu{\flaw kA}$. Finally let
$b=\card{\nset n\setminus Q}>0$ and define $\hat\nu,\hat\mu$ on $\nset n\times\nset s$ by
$\hat\nu(x,a)=\nu_x(a)/b$ and $\hat\mu(x,a)=\mu_x(a)/b$ for $x\notin Q$, and by $0$ for $x\in Q$; as
$1/b$ cancels in the logarithm, $\KL{\hat\nu}{\hat\mu}=b^{-1}\sum_{x\notin Q}\KL{\nu_x}{\mu_x}\le
\CK K\,\KL\nu\mu/b$.

\section{Elimination and passage between fields}\label{sec:fields}

\subsection{Eliminating sites}\label{sec:reduction}

Once the colours outside a set $B$ are revealed, \cref{sec:field} applies its induction
hypothesis on $B$ to the network obtained from $w$ by eliminating the other sites. If $z$ has only neighbours $x,y$, with $w_{xz}=a$ and $w_{zy}=c$, minimising
$a(g_x-t)^2+c(t-g_y)^2$ over $t$ leaves $\frac{ac}{a+c}(g_x-g_y)^2$: elimination creates the edge
$ac/(a+c)$, whereas the zero extension in $\Rm mw$ sets $g_z=0$ and keeps $ag_x^2+cg_y^2$.

Let $v$ be a weight on $\nset n$, $z\in\nset n$ and $s_z=\sum_yv_{zy}$. The \emph{elimination}
$v^{(z)}$ of $z$ has $v^{(z)}_{xy}=0$ if $x=z$, $y=z$ or $x=y$, and
$v^{(z)}_{xy}=v_{xy}+v_{xz}v_{zy}/s_z$ otherwise. For a sequence $l$ in $\nset n$, $v^l$
eliminates the terms of $l$ in turn. For $B\subseteq\nset n$, $\wB wB=w^l$ with $l$ the increasing
enumeration of $\nset n\setminus B$, and if $\card B=b$ and $e_B\colon\nset b\to B$ is increasing,
$\whB wB_{ij}=\wB wB_{e_B(i)e_B(j)}$. For $r\colon\nset n\to\R$ put
$\pi_r(B)=\prod_{x\in B}r_x\prod_{x\notin B}(1-r_x)$ and $\E_rF=\sum_{B\subseteq\nset n}\pi_r(B)F(B)$,
the mean under independent retention when $0\le r\le1$.

\begin{lemma}\label{lem:elimination}
Let $w$ be a weight on $\nset n$ and $B\subseteq B'\subseteq\nset n$.
\begin{enumerate}[label=(\roman*)]
\item $\wB wB$ is a weight on $\nset n$, and $\wB wB_{xy}=0$ unless $x,y\in B$. If two finite
sequences $l,l'$ in $\nset n$ have the same elements, then $\Dw{w^l}g=\Dw{w^{l'}}g$ for every
$g\colon\nset n\to\R$. For every $g\colon\nset n\to\R$ with $g\ge0$ there is
$G\colon\nset n\to\R$ with $G\ge0$, $G_x=g_x$ for $x\in B$ and $\Dw{\wB wB}g=\Dw wG$.
\item $\wB w{B'}_{xy}\le\wB wB_{xy}$ for all $x,y\in B$.
\item If $w$ is connected and $\card B\ge1$, then $\whB wB$ is connected.
\item Let $w$ be connected and $m,m',b\in\N$ with $m\ge1$, $2m\le n$, $\card B=b\ge2$,
$1\le m'\le b$ and $b/m'\le(n/m)^2$. Then $\Rm{m'}{\whB wB}\le127800\,\Rm mw$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $g^t$ be $g$ with $g_z$ replaced by $t$. Expanding, $\Dw v{g^t}$ is the energy of the pairs
avoiding $z$ plus $\sum_yv_{zy}(t-g_y)^2$, least at $\bar t=\sum_yv_{zy}g_y/s_z$. If $s_z=0$, all
incident weights vanish. The minimisation is constant in $t$, and the convention $\bar t=0$ gives the
same formula. So $v^{(z)}$ is a weight with $\Dw{v^{(z)}}g=\Dw v{g^{\bar t}}\le\Dw vg$. By induction
along $l$, $\Dw{v^l}f$ is the least $\Dw vg$ over $g=f$ off $l$, attained by inserting the means
backwards, which keeps $f\ge0$; so it depends only on the elements of $l$, and rows of eliminated
sites stay zero.

(ii) For $x\ne y$, $\Dw v{\ind{\{x\}}+\ind{\{y\}}}-\Dw v{\ind{\{x\}}}-\Dw v{\ind{\{y\}}}=-2v_{xy}$, so
a weight is determined by its energies. Hence (i) gives $\wB wB=(\wB w{B'})^{l'}$ with $l'$
enumerating $\nset n\setminus B$, and elimination never decreases the remaining entries.

(iii) Zero energy for a connected weight forces constancy. By (i), applied to its zero extension, a
nonnegative function of zero energy for $\whB wB$ extends to one for $w$, so the indicator of a
component of $\whB wB$ is constant.

(iv) Let $M=n/m$, $1\le M'\le M^2$, $g\ge0$ on $\nset b$, $G$ as in (i) for the zero extension
of $g\circ e_B^{-1}$, and $a=\sqrt{u[G^2]}$. The centre change of \cref{lem:truncated}(i),
$W_{M'}\le2W_M$ (as $\log M'\le2\log M$), summing over $\nset n\supseteq B$ and \cref{lem:walk}(i) give
\[
\TM{M'}{\unif{\nset b}}g\le\frac{18\cdot2n}{b}\TM MuG\le\frac{36\cdot71}{b}\Rm mw\,\Dw wG
=\frac{2556}{b}\Rm mw\,\Dw{\whB wB}g.
\]
For $U$ admissible in $\Rm{m'}{\whB wB}$ and $g$ vanishing off $U$, apply this to
$\abs g$, of energy at most that of $g$, with $M'=b/m'$, and the support bound of
\cref{lem:truncated}(iii) with $q=\card U/b$; as $\log(b/\max(m',\card U))\le\min(\log(1/q),\log M')$,
\[
\log\frac b{\max(m',\card U)}\sum_ig_i^2\le50\cdot2556\,\Rm mw\,\Dw{\whB wB}g
=127800\,\Rm mw\,\Dw{\whB wB}g.
\]
Infima over $g$ bound every quotient in $\Rm{m'}{\whB wB}$ by $127800\,\Rm mw$; if $\Rm mw=0$, a
point indicator in $U$ makes the logarithm vanish.
\end{proof}

\begin{proposition}\label{prop:energy}
Let $n\in\N$ and let $w$ be a weight on $\nset n$.
\begin{enumerate}[label=(\roman*)]
\item Let $\Gamma\ge1$, let $d$ be a real $\nset n\times\nset n$ matrix with $d_{ij}=d_{ji}\ge0$ for
all $i,j$ and $d_{ij}\le\Gamma(d_{iz}+d_{zj})$ for pairwise distinct $i,j,z$, and let
$p\colon\nset n\to\R$ with $0\le p_x\le1$ and $1-p_x\le1/(4\Gamma)$ for every $x$. Then
\[
\E_p\Bigl[\sum_{i,j}\wB wB_{ij}d_{ij}\Bigr]\le2\sum_{i,j}w_{ij}d_{ij}.
\]
\item Let $K\ge1$ and $\delta$ be real with $0\le\delta\le1/(24K^6)$, let $s\in\N$,
$k\colon\nset s\to\N$, and $A,A'\colon\nset n\times\nset s\to\R$ with $1\le A'_{xa}\le K$,
$A_{xa}>0$ and $1-\delta\le A_{xa}/A'_{xa}\le1$ for all $x,a$. For $\sigma\colon\nset n\to\nset s$
put $r^\sigma_x=A_{x,\sigma(x)}/A'_{x,\sigma(x)}$. Then for every $f\colon\nset s^{\nset n}\to\R$
\[
\sum_\sigma\flaw k{A'}(\sigma)\sum_{B\subseteq\nset n}\pi_{r^\sigma}(B)\sum_{x<y}\wB wB_{xy}
\frac{(f(\sigma)-f(\sw\sigma xy))^2}{2A_{x,\sigma(x)}A_{y,\sigma(y)}}
\le\frac2{(1-\delta)^2}\form{A'}(f).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For a weight $v$ put $P(v)=\sum_{i,j}v_{ij}d_{ij}$ and $V_z(v)=\sum_iv_{iz}d_{iz}\ge0$, and fix
$x$. For distinct $i,j\ne x$, $v^{(x)}_{ij}d_{ij}\le v_{ij}d_{ij}+\Gamma(v_{ix}v_{xj}/s_x)(d_{ix}+d_{xj})$,
and $v^{(x)}$ vanishes on row and column $x$ and on the diagonal. By symmetry and $\sum_jv_{xj}/s_x\le1$,
\[
P(v^{(x)})\le P(v)+2(\Gamma-1)V_x(v),\qquad
V_y(v^{(x)})\le V_y(v)+(\Gamma-1)v_{xy}d_{xy}+\Gamma\frac{v_{xy}}{s_x}V_x(v)\quad(y\ne x),
\]
so a sum of $V_y$ over $y\ne x$ grows by at most $(2\Gamma-1)V_x(v)$. For a sequence $l$ of
distinct sites let $\E^l$ average over sets $T$ of terms of $l$ with weight
$\prod_{x\in T}p_x\prod_{x\in l\setminus T}(1-p_x)$, so that
$\E^{(x,l)}F=p_x\E^l[F(T\cup\{x\})]+(1-p_x)\E^lF$, and let $v^{l\setminus T}$ eliminate the terms
outside $T$ in the order of $l$. We prove by induction on $l$ that
$\E^l[P(v^{l\setminus T})]\le P(v)+\sum_{y\in l}V_y(v)$ for every weight $v$. For $(x,l)$, the
hypothesis for $v$ when $x$ is retained and for $v^{(x)}$ when it is eliminated, with the two
estimates, gives
\[
\begin{aligned}
\E^{(x,l)}[P(v^{(x,l)\setminus T})]
&\le p_x\Bigl(P(v)+\sum_{y\in l}V_y(v)\Bigr)
+(1-p_x)\Bigl(P(v^{(x)})+\sum_{y\in l}V_y(v^{(x)})\Bigr)\\
&\le P(v)+\sum_{y\in l}V_y(v)+(1-p_x)(4\Gamma-3)V_x(v).
\end{aligned}
\]
The last summand is at most $V_x(v)$, as $(1-p_x)(4\Gamma-3)\le4\Gamma(1-p_x)\le1$. For the
increasing enumeration of $\nset n$ and $v=w$, $\E^l=\E_p$, $v^{l\setminus T}=\wB wT$ and
$\sum_yV_y(w)=P(w)$.

(ii) Let $\mu'=\flaw k{A'}$ and $d_{xy}=\dA{A'}xy$, so $d$ is symmetric and nonnegative and
$\form{A'}(f)=P(w)/2$. With $S_{xy}=\sum_\sigma\mu'(\sigma)(f(\sigma)-f(\sw\sigma xy))^2$,
$1\le A'\le K$ gives $2d_{xy}\le S_{xy}\le2K^2d_{xy}$, and as precomposition with $(a\,b)$ is an
involution of $\Col k$ changing two factors in $[1,K]$ of $\prod_xA'_{x,\sigma(x)}$,
$\sum_\sigma\mu'(\sigma)h(\sw\sigma ab)^2\le K^2\sum_\sigma\mu'(\sigma)h(\sigma)^2$ for every $h$. For
distinct $x,y,z$, $(x\,z)(z\,y)(x\,z)=(x\,y)$, so with $g=f-f^{xz}$, $h=f-f^{zy}$ and
$\tau=\sw\sigma xz$, $f(\sigma)-f(\sw\sigma xy)=g(\sigma)+h(\tau)+g(\sw\tau zy)$; squaring with the
factor $3$ and reindexing once and twice gives $S_{xy}\le3((1+K^4)S_{xz}+K^2S_{zy})$, hence
$d_{xy}\le3K^2(1+K^4)d_{xz}+3K^4d_{zy}\le6K^6(d_{xz}+d_{zy})$, and (i) applies with $\Gamma=6K^6$ and $p_x=1-\delta$, as
$\delta\le1/(4\Gamma)<1$.

Fix $\sigma$, $r=r^\sigma$ and $x\ne y$. As $\wB wB_{xy}=0$ unless $x,y\in B$,
$\E_r[\wB wB_{xy}]=r_xr_y\E_rG$ with $G(B)=\wB w{B\cup\{x,y\}}_{xy}$, and likewise for $1-\delta$.
By \cref{lem:elimination}(ii) $G$ is nonincreasing, so lowering one coordinate of $r$ to $1-\delta$
moves weight from $G(T\cup\{z\})$ to $G(T)\ge G(T\cup\{z\})$, and
$\E_r[\wB wB_{xy}]\le r_xr_y(1-\delta)^{-2}\E_{1-\delta}[\wB wB_{xy}]$. Multiply by
$\mu'(\sigma)(f(\sigma)-f(\sw\sigma xy))^2/(2A_{x,\sigma(x)}A_{y,\sigma(y)})$ and sum. Since
$r_x/A_{x,\sigma(x)}=1/A'_{x,\sigma(x)}$, the sum over $\sigma$ is $d_{xy}$, and by the zero diagonal
of $\wB wB$ and (i) the left side of (ii) is at most
\[
\frac{\sum_{x<y}\E_{1-\delta}[\wB wB_{xy}]d_{xy}}{(1-\delta)^2}
=\frac{\E_{1-\delta}[P(\wB wB)]}{2(1-\delta)^2}\le\frac{P(w)}{(1-\delta)^2}
=\frac{2\form{A'}(f)}{(1-\delta)^2}.\qedhere
\]
\end{proof}

\subsection{Changing the field and completing \texorpdfstring{\cref{thm:field}}{Theorem A}}\label{sec:field}

This subsection proves the second inequality of \cref{thm:field} by lowering the field in steps. Let
$\mu'=\flaw k{A'}$ and $A\le A'$. Draw $\sigma$ from $\mu'$ and retain each site $x$ independently
with probability $r_x=A_{x,\sigma(x)}/A'_{x,\sigma(x)}$, revealing the colours of the other sites.
A retained site contributes $A'_{x,\sigma(x)}r_x=A_{x,\sigma(x)}$ to the joint law, and a revealed site
contributes $A'_{x,\sigma(x)}(1-r_x)$, which is fixed by the observation. Given the observation, the
hidden colouring therefore has the field law for the lower field $A$, conditioned on the observed
pins. \Cref{prop:reveal} shows that the observation carries at most $O_K(\delta)$ of the entropy
when $1-\delta\le A/A'\le1$; its proof applies \cref{thm:marginal}(ii) to pinned classes.

\needspace{14\baselineskip}
\begin{proposition}\label{prop:reveal}
Let $n,s\in\N$, $k\colon\nset s\to\N$, $c\in\nset s$, $A,A'\colon\nset n\times\nset s\to\R$ and
$\delta\le1$ real with $1-\delta\le A_{xa}/A'_{xa}\le1$ for all $x,a$, and put $\mu'=\flaw k{A'}$.
For $\sigma\colon\nset n\to\nset s$, $B\subseteq\nset n$ and $x\in\nset n$ let
$r_x(\sigma)=A_{x,\sigma(x)}/A'_{x,\sigma(x)}$,
\[
J_B(\sigma)=\mu'(\sigma)\prod_{x\in B}r_x(\sigma)\prod_{x\notin B}(1-r_x(\sigma)),
\]
let $\pi_B\sigma$ be the map equal to $c$ on $B$ and to $\sigma$ off $B$, and for
$G\colon\nset s^{\nset n}\to\R$ and $\tau\colon\nset n\to\nset s$ put $M_B[G](\tau)=\sum_{\sigma:\pi_B\sigma=\tau}G(\sigma)$, a product of functions inside $M_B[\cdot]$ or $M_H[\cdot]$ being taken pointwise, and
$E_B(\tau)=\{\sigma\in\Col k:\sigma(x)=\tau(x)\text{ for }x\notin B\}$. For
$F\colon\nset s^{\nset n}\to\R$ let
\[
H(F)=\sum_{B}\sum_{\tau}M_B[J_BF](\tau)\log\frac{M_B[J_BF](\tau)}{M_B[J_B](\tau)}
-(\mu'F)\log(\mu'F),
\]
all sums running over $B\subseteq\nset n$ and $\tau\colon\nset n\to\nset s$.
\begin{enumerate}[label=(\roman*)]
\item If $A_{xa}>0$ and $A'_{xa}>0$ for all $x,a$, then for every $F\colon\nset s^{\nset n}\to\R$
\[
\Ent_{\mu'}F=\sum_B\sum_\tau M_B[J_B](\tau)\,\Ent_{\cond{(\flaw kA)}{E_B(\tau)}}F+H(F).
\]
\item If $K\ge1$ is real, $\sum_ak_a=n\ge1$, $1\le A'_{xa}\le K$ for all $x,a$ and $\delta\ge0$,
then every $F\ge0$ satisfies $H(F)\le(2\DK K+2)\,\delta\,\Ent_{\mu'}F$, where
$\DK K=\min(4K^6+4,2K^4+10)$.
\end{enumerate}
\end{proposition}

When $A'>0$, $\sum_ak_a=n$ and $0\le r_x(\sigma)\le1$, $J_B(\sigma)$ is the joint probability
of the colouring and the retained set, and $(B,\pi_B\sigma)$ is the observation; the filling colour
$c$ only encodes the restriction to the complement of $B$.

\begin{proof}
(i) Let $\tau=\pi_B\sigma_0$ for some $\sigma_0$, and let $\sigma\in E_B(\tau)$. Splitting
$\prod_xA'_{x,\sigma(x)}$ over $B$ and its complement gives
$J_B(\sigma)=\varphi_B(\tau)\prod_xA_{x,\sigma(x)}$, where
$\varphi_B(\tau)=\prod_{x\notin B}A'_{x,\tau(x)}(1-A_{x,\tau(x)}/A'_{x,\tau(x)})A_{x,\tau(x)}^{-1}$
divided by $\sum_{\rho\in\Col k}\prod_xA'_{x,\rho(x)}$ depends on $\tau$ only; for $\sigma\notin\Col k$,
$J_B(\sigma)=0$. Since $\pi_B\sigma=\tau$ holds exactly when $\sigma$ agrees with $\tau$ off $B$, and
both sides vanish when $E_B(\tau)$ is empty or $\tau$ is not of the form $\pi_B\sigma_0$,
\begin{equation}\label{eq:field-cond}
\ind{\{\pi_B\sigma=\tau\}}J_B(\sigma)=M_B[J_B](\tau)\,\cond{(\flaw kA)}{E_B(\tau)}(\sigma)
\qquad\text{for all }B,\tau,\sigma .
\end{equation}
Write $q=\cond{(\flaw kA)}{E_B(\tau)}$ and $M=M_B[J_B](\tau)$. Multiplying \eqref{eq:field-cond} by
$F$ and by $F\log F$ and summing over $\sigma$ gives $M_B[J_BF](\tau)=M\,qF$ and
$M\Ent_qF+M_B[J_BF](\tau)\log(M_B[J_BF](\tau)/M)=\sum_{\pi_B\sigma=\tau}J_B(\sigma)F(\sigma)\log F(\sigma)$,
both sides being $0$ if $M=0$. Sum over $\tau$ and $B$. As
$\sum_B\prod_{x\in B}r_x\prod_{x\notin B}(1-r_x)=\prod_x(r_x+1-r_x)=1$, we have $\sum_BJ_B=\mu'$, so
the right sides add up to $\mu'[F\log F]$; subtracting $(\mu'F)\log(\mu'F)$ gives (i).

(ii) Put $\mu=\mu'$, $Z=\mu F$ and $R_B(\sigma)=\prod_{x\in B}r_x(\sigma)\prod_{x\notin B}(1-r_x(\sigma))$,
so $J_B(\sigma)F(\sigma)=\mu(\sigma)F(\sigma)R_B(\sigma)$. The retained set is sampled in two stages:
first retain each site independently with probability $1-\delta$, giving a set $H$, then reveal each
site $x\notin H$ with conditional probability $(1-r_x(\sigma))/\delta$ (for $\delta=0$ retain
everything), so that $(B,\pi_B\sigma)$ is simulated from $(H,\pi_H\sigma)$. In formulas, with
$q_x=1-r_x(\sigma)$, expanding $r_x=(1-\delta)+(\delta-q_x)$ for $x\in B$ gives
\[
R_B(\sigma)=\sum_{H\subseteq B}T_{H,B}(\sigma),\qquad
T_{H,B}(\sigma)=(1-\delta)^{\card H}\prod_{x\in B\setminus H}(\delta-q_x)\prod_{x\notin B}q_x\ge0 .
\]
For $H\subseteq B$, $T_{H,B}(\sigma)$ depends on $\sigma$ only off $H$, hence only on $\pi_H\sigma$,
and $\pi_B\pi_H\sigma=\pi_B\sigma$. Therefore, for every $G$,
$M_B[GR_B](\tau_0)=\sum_{H\subseteq B}\sum_{\tau:\pi_B\tau=\tau_0}T_{H,B}(\tau)M_H[G](\tau)$.
Apply the log-sum inequality
$(\sum_i\alpha_ia_i)\log\frac{\sum_i\alpha_ia_i}{\sum_i\alpha_ib_i}\le\sum_i\alpha_ia_i\log\frac{a_i}{b_i}$
for $\alpha_i,a_i,b_i\ge0$ with $a_i=0$ whenever $b_i=0$ (it follows from $u\log(u/v)\ge u-v$) to
$a=M_H[\mu F](\tau)$, $b=M_H[\mu](\tau)$, and sum over $B$ and $\tau_0$. Since
$\sum_{B\supseteq H}T_{H,B}=(1-\delta)^{\card H}\prod_{x\notin H}(\delta-q_x+q_x)
=(1-\delta)^{\card H}\delta^{n-\card H}=:\omega_H$,
\begin{equation}\label{eq:field-twostage}
H(F)\le\sum_H\omega_H\sum_\tau M_H[\mu F](\tau)\log\frac{M_H[\mu F](\tau)}{M_H[\mu](\tau)}-Z\log Z .
\end{equation}
If $Z=0$, then $\mu(\sigma)F(\sigma)=0$ for every $\sigma$, every term vanishes and $\Ent_\mu F=0$. Let $Z>0$, $\nu(\sigma)=\mu(\sigma)F(\sigma)/Z$ and
$D=\KL\nu\mu$, so that $\Ent_\mu F=ZD$. The inner sum in \eqref{eq:field-twostage} equals
$ZG(H)+Z\log Z$, where $G(H)=\sum_\sigma\nu(\sigma)\log(M_H[\nu](\pi_H\sigma)/M_H[\mu](\pi_H\sigma))$
is the divergence of the laws of $\pi_H\sigma$, and $\sum_H\omega_H=1$. It remains to show
$\sum_H\omega_HG(H)\le(2\DK K+2)\delta D$.

Splitting $\log(\nu/\mu)$ over the classes $\{\pi_H\sigma=\tau\}$ gives
$D-G(H)=\sum_\tau M_H[\nu](\tau)\KL{\cond\nu{E_H(\tau)}}{\cond\mu{E_H(\tau)}}\ge0$, while $G(H)\ge0$ by $u\log(u/v)\ge u-v$; likewise, for
$x\in H$, $G(H\setminus\{x\})-G(H)=\sum_\tau M_H[\nu](\tau)
\KL{(\cond\nu{E_H(\tau)})_x}{(\cond\mu{E_H(\tau)})_x}$. If $M_H[\nu](\tau)>0$, then $E_H(\tau)\neq\emptyset$
and $\cond\nu{E_H(\tau)}$ is a law vanishing off $E_H(\tau)$, so \cref{thm:marginal}(ii) with
$Q=\nset n\setminus H$, together with $\CK K\le\DK K$ (\cref{prop:permanent}), gives
\[
\sum_{x\in H}\bigl(G(H\setminus\{x\})-G(H)\bigr)\le\DK K\,(D-G(H))\le\DK K\,D .
\]
Let $G_m$ be the average of $G$ over $\card H=m$. Each set of size $m$ arises as $H\setminus\{x\}$
from $n-m$ sets of size $m+1$, so $G_m$ is the average over $\card H=m+1$ of
$(m+1)^{-1}\sum_{x\in H}G(H\setminus\{x\})$, and $G_m\le G_{m+1}+\DK KD/(m+1)$. As $G_n=0$,
$G_m\le\DK KD\sum_{j=m}^{n-1}(j+1)^{-1}$. For $2m\ge n$ each term is at most $2/n$, so
$G_m\le2\DK KD(n-m)/n$; for $2m<n$, $G_m\le D\le2D(n-m)/n$. In both cases
$G_m\le(2\DK K+2)D(n-m)/n$. Since $\omega_H\ge0$ depends only on $\card H$ and
$\sum_H\omega_H(n-\card H)=\sum_x\sum_{H\not\ni x}\omega_H=n\delta$,
\[
\sum_H\omega_HG(H)=\sum_{m=0}^n\binom nm(1-\delta)^m\delta^{n-m}G_m
\le\frac{(2\DK K+2)D}{n}\sum_H\omega_H(n-\card H)=(2\DK K+2)\delta D .
\]
Multiplying by $Z$ proves (ii).
\end{proof}

For real $L$ and $C$ let $\LSI LC$ be the assertion that for all $n,s,k,w$ as in \cref{thm:field},
every $A$ with $1\le A_{xa}\le L$ for all $x,a$ and every $f\colon\nset s^{\nset n}\to\R$,
$\Ent_{\flaw kA}(f^2)\le C\,\Rm{\minc k}w\,\form A(f)$. By \eqref{eq:uniform-functional},
$\LSI1{10^{21}}$ holds.

\begin{proof}[Proof of the second inequality of \cref{thm:field}]
\emph{Step.} Let $K,c,L\ge1$ with $cL\le K$, $1-1/c\le\delta:=1/(256K^6)$, $C\ge0$, and assume
$\LSI LC$; we prove $\LSI{cL}{511200\,C}$. Fix $n,s,k,w$, $A'$ with values in $[1,cL]$ and $f$; put
$A=\max(1,A'/c)$ entrywise, $\mu'=\flaw k{A'}$, $F=f^2$, $Z=\mu'F$, $E=\Ent_{\mu'}F$ and
$m=\minc k$. Then $1\le A\le L$, $A'\le K$ and $1-\delta\le1/c\le A/A'\le1$; also $n\ge2$,
$1\le m$, $2m\le n$, $\Rm mw\ge0$ and $\form{A'}(f)\ge0$. If $Z=0$ then $E=0$ and the bound holds. Let $Z>0$ and
$\Psi=F\log F-F\log Z-F+Z\ge0$. For every law $p$,
$p\Psi-\Ent_pF=(pF)\log(pF)-(pF)\log Z-pF+Z\ge0$, and $\mu'\Psi=E$.

Apply \cref{prop:reveal} with the colour $0$ in place of $c$. By (ii) and $\DK K\le4K^6+4$, the term $H(F)$ is at most
$(8K^6+10)\delta E\le E/4$. In (i) take $B,\tau$ with $M_B[J_B](\tau)>0$. Then $E_B(\tau)\ne\emptyset$
and $q=\cond{(\flaw kA)}{E_B(\tau)}$ is a law. Let $k'_a=k_a-\card{\{x\notin B:\tau(x)=a\}}$ be the
residual counts, call $(B,\tau)$ \emph{good} if $m^2\le n$ or $k_a\le2k'_a$ for every $a$, let
$\ind{\mathrm{bad}}(B,\tau)=1$ if $(B,\tau)$ is not good and $\ind{\mathrm{bad}}(B,\tau)=0$ otherwise, and put
\[
\mathcal E_{B,\tau}(f)=\sum_{x<y}\wB wB_{xy}\,\frac12\sum_\sigma q(\sigma)
\frac{(f(\sigma)-f(\sw\sigma xy))^2}{A_{x,\sigma(x)}A_{y,\sigma(y)}}\ge0 .
\]

\emph{Good fibres.} If $(B,\tau)$ is good, then $\Ent_qF\le127800\,C\,\Rm mw\,\mathcal E_{B,\tau}(f)$.
Indeed, let $b=\card B$ and $e_B\colon\nset b\to B$ be increasing. The map $\varepsilon$ of the proof of \cref{thm:marginal}(ii), with
$Q=\nset n\setminus B$ and $e=e_B$, carries $\flaw{k'}{\widehat A}$ with $\widehat A_{ia}=A_{e_B(i),a}$ to $q$; it commutes with exchanges inside $B$ and preserves both factors of
each denominator, and $\wB wB$ vanishes off $B\times B$, so $\Ent_qF$ and $\mathcal E_{B,\tau}(f)$ become
the entropy and the form of $(k',\widehat A,\whB wB)$. Restricting further to the $t$ colours with
$k'_a>0$, enumerated increasingly, preserves law, entropy and form, because a colour with $k'_a=0$ never
occurs; the new counts are at least $1$ and sum to $b$. If $t\le1$ the class has at most one element
and the entropy is $0$. If $t\ge2$, then $b\ge2$, $\whB wB$ is a connected weight (\cref{lem:elimination}(iii)),
and $\LSI LC$ gives the bound with $\Rm{m'}{\whB wB}$, where $1\le m'\le b$ is the least positive
residual count. If $m^2\le n$, then $b/m'\le n\le(n/m)^2$; otherwise $m\le k_a\le2k'_a=2m'$ for a colour
attaining $m'$, so $b/m'\le2n/m\le(n/m)^2$. \Cref{lem:elimination}(iv) gives
$\Rm{m'}{\whB wB}\le127800\,\Rm mw$.

\emph{Exceptional fibres.} On every fibre $\Ent_qF\le q\Psi$. Fix $\sigma\in\Col k$; then
$\sum_BR_B(\sigma)\ind{\mathrm{bad}}(B,\pi_B\sigma)\le1/8$. This sum vanishes if $m^2\le n$. If $n<m^2$
and colour $a$ fails, at least $\lfloor k_a/2\rfloor+1$
sites of colour $a$ lie outside $B$, so some such set $T$ of that size is disjoint from $B$, which has
probability $\prod_{x\in T}(1-r_x)\le\delta^{\card T}$. As $2(\lfloor k_a/2\rfloor+1)\ge k_a$, and
$sm\le n<m^2$ gives $s<m$,
\[
\sum_BR_B(\sigma)\ind{\mathrm{bad}}(B,\pi_B\sigma)\le\sum_a\binom{k_a}{\lfloor k_a/2\rfloor+1}
256^{-\lfloor k_a/2\rfloor-1}\le\sum_a2^{k_a}16^{-k_a}\le s\,8^{-m}\le m\,8^{-m}\le\frac18,
\]
the last step by $m\le8^{m-1}$.

\emph{Summation.} By the two estimates,
$\Ent_qF\le127800\,C\,\Rm mw\,\mathcal E_{B,\tau}(f)+\ind{\mathrm{bad}}(B,\tau)\,q\Psi$ on every fibre.
Multiply by $M_B[J_B](\tau)$ and sum. By \eqref{eq:field-cond} the energy terms add up to
$\sum_\sigma\mu'(\sigma)\sum_BR_B(\sigma)\sum_{x<y}\wB wB_{xy}
(f(\sigma)-f(\sw\sigma xy))^2/(2A_{x,\sigma(x)}A_{y,\sigma(y)})$, which is at most
$2(1-\delta)^{-2}\form{A'}(f)\le\frac52\form{A'}(f)$ by \cref{prop:energy}(ii), as $\delta\le1/(24K^6)$ and
$\delta\le1/256$. The exceptional terms add up to
$\sum_\sigma\mu'(\sigma)\Psi(\sigma)\sum_BR_B(\sigma)\ind{\mathrm{bad}}(B,\pi_B\sigma)\le\mu'\Psi/8=E/8$.
With $H(F)\le E/4$, \cref{prop:reveal}(i) gives
\[
\Bigl(1-\frac14-\frac18\Bigr)E\le127800\,C\,\Rm mw\cdot\frac52\,\form{A'}(f),
\]
that is $E\le511200\,C\,\Rm mw\,\form{A'}(f)$, since $\frac85\cdot\frac52\cdot127800=511200$.

\emph{Iteration.} Let $J=\ceilp{256K^6\log K}$. If $K=1$, then $J=0$, the field of \cref{thm:field} is identically $1$ and
\eqref{eq:uniform-functional} is the required bound with $\bK1=10^{21}$. If $K>1$, then $J\ge256K^6\log K>0$; put
$c=K^{1/J}\ge1$, so $c^J=K$ and $1-1/c\le\log c=(\log K)/J\le1/(256K^6)$. By induction on $j\le J$,
$\LSI{c^j}{10^{21}\cdot511200^j}$: the case $j=0$ is \eqref{eq:uniform-functional}, and the step with
$L=c^j$ applies as $c\cdot c^j\le c^J=K$. At $j=J$, the field $A$ of \cref{thm:field} satisfies
$\Ent_{\flaw kA}(f^2)\le\bK K\Rm mw\form A(f)$ for every $f$.

\emph{Conclusion.} Take $\sigma_0\in\Col k$, which is nonempty as $\sum_ak_a=n$, and sites $x,y$ of colours $0$ and $1$. Then
$\sw{\sigma_0}xy\ne\sigma_0$ lies in $\Col k$ and both have positive mass, so
$0<\flaw kA(\sigma_0)<1$ and $f_0=\ind{\{\sigma_0\}}$ has
$\Ent_{\flaw kA}(f_0^2)=-\flaw kA(\sigma_0)\log\flaw kA(\sigma_0)>0$. Hence $\bK K\Rm mw>0$, as
else the bound fails at $f_0$, and dividing on every
$f$ with $\Ent_{\flaw kA}(f^2)>0$ and taking the infimum gives $1\le\bK K\,\Rm mw\,\rhoex kAw$.
\end{proof}

\section{Dependence on \texorpdfstring{$K$}{K} and an open problem}\label{sec:open}

Let $K\ge1$ be real. The inequality of \cref{thm:marginal}(i) holds, for all $n$, all $n\times n$
matrices $A$ with entries in $[1,K]$ and all laws $\nu$ on $\Sn n$, with $C$ in place of $\CK K$ for
every real $C\ge4$ with $16\log K\le(C-4)\log((C-2)/(2K^2))$, for instance $C=4$ at $K=1$. For $K>1$
exactly one real $C>4$ satisfies $(C-4)\log((C-2)/(2K^2))=16\log K$.

For $K>1$, what is the least constant $C$ such that the inequality of \cref{thm:marginal}(i) holds
with $C$ in place of $\CK K$ for all $n$, all $n\times n$ matrices with entries in $[1,K]$ and all laws
$\nu$ on $\Sn n$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0167 at commit 6109dad9},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@online{SalezMultislice,
  author     = {Salez, Justin},
  title      = {A sharp log-{Sobolev} inequality for the multislice},
  date       = {2020-04-13},
  eprinttype = {arxiv},
  eprint     = {2004.05833v1}
}

@online{HermonSalezProducts,
  author     = {Hermon, Jonathan and Salez, Justin},
  title      = {The interchange process on high-dimensional products},
  date       = {2021-01-27},
  eprinttype = {arxiv},
  eprint     = {1905.02146v2}
}

@online{ZhuExclusion,
  author  = {Zhu, Haoran},
  title   = {Symmetric exclusion versus independent random walks via the {Octopus} inequality},
  version = {1},
  date    = {2026},
  url     = {https://haoran-horace-zhu.github.io/papers/symmetric-exclusion-independent-random-walks/v1.pdf}
}

@online{ZhuWalks,
  author = {Zhu, Haoran},
  title  = {Random walks versus the interchange process},
  date   = {2026},
  url    = {https://haoran-horace-zhu.github.io/assets/pdf/zhu-random-walks-versus-interchange-process.pdf}
}

@online{ZhuInterchange,
  author = {Zhu, Haoran},
  title  = {The interchange process versus independent random walks},
  date   = {2026},
  url    = {https://haoran-horace-zhu.github.io/assets/pdf/zhu-interchange-process-versus-independent-random-walks.pdf}
}

@article{GMTProfile,
  author       = {Goel, Sharad and Montenegro, Ravi and Tetali, Prasad},
  title        = {Mixing time bounds via the spectral profile},
  journaltitle = {Electronic Journal of Probability},
  volume       = {11},
  pages        = {1--26},
  year         = {2006},
  doi          = {10.1214/EJP.v11-300}
}

@online{CLLPermanent,
  author     = {Carlen, Eric and Lieb, Elliott H. and Loss, Michael},
  title      = {An inequality of {Hadamard} type for permanents},
  date       = {2005-08-04},
  eprinttype = {arxiv},
  eprint     = {math/0508096v1}
}

@online{BCEntropy,
  author     = {Bristiel, Alexandre and Caputo, Pietro},
  title      = {Entropy inequalities for random walks and permutations},
  date       = {2022-05-10},
  eprinttype = {arxiv},
  eprint     = {2109.06009v3}
}

@online{AJKPVIndependence,
  author     = {Anari, Nima and Jain, Vishesh and Koehler, Frederic and Pham, Huy Tuan and Vuong, Thuy-Duong},
  title      = {Entropic Independence {I}: Modified Log-{Sobolev} Inequalities for Fractionally Log-Concave Distributions and High-Temperature {Ising} Models},
  date       = {2021-11-05},
  eprinttype = {arxiv},
  eprint     = {2106.04105v2}
}

@online{LiComparison,
  author       = {Li, Yifeng},
  title        = {Comparison of Interchange Processes on Weighted Graphs and Linear-Size Quantum Cut Sparsifiers in Fixed Local Dimension},
  version      = {1},
  date         = {2026-12-27},
  organization = {Zenodo},
  doi          = {10.5281/zenodo.25679025}
}

@online{HermonPeres,
  author     = {Hermon, Jonathan and Peres, Yuval},
  title      = {A characterization of {$L_2$} mixing and hypercontractivity via hitting times and maximal inequalities},
  date       = {2017-03-08},
  eprinttype = {arxiv},
  eprint     = {1609.07557v3}
}

@article{Kirszbraun,
  author       = {Kirszbraun, M.},
  title        = {{\"U}ber die zusammenziehende und {Lipschitzsche} {Transformationen}},
  journaltitle = {Fundamenta Mathematicae},
  volume       = {22},
  number       = {1},
  date         = {1934},
  pages        = {77--108},
  doi          = {10.4064/fm-22-1-77-108}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row names the declarations that state the numbered result, or the part of it named in the row,
and the files that contain them. A path such as \texttt{B0167/Statements/Main.lean} denotes the file
\path{batches/B0167/B0167/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0167}, and the names in it are relative to the namespace \texttt{B0167}. A path
such as \texttt{B0118/Statements/Main.lean} denotes the file
\path{batches/B0167/B0118/Statements/Main.lean} at the same commit, one of the unchanged copies of the
files of batch \texttt{B0118} that batch \texttt{B0167} imports, and the names in it are relative to
the namespace \texttt{B0118}. A path such as \texttt{P0053/Theorems.lean} denotes the file
\path{papers/P0053/lean/P0053/Theorems.lean} of the Lake project of \cite{li2026math}, which requires
Mathlib and batch \texttt{B0167}, and the names in it are relative to the namespace \texttt{P0053}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:field}] \path{Statements.BoundedFieldTruncatedProfile}, \path{bounded_field_truncated_profile}, \path{R0418}, \path{thm_bounded_field}, in \path{B0167/Statements/Main.lean}, \path{B0167/Field/UpperBound.lean}, \path{B0167/Verify.lean}, \path{P0053/Theorems.lean}
\item[\cref{thm:interchange}] \path{Statements.InterchangeVersusOneParticle}, \path{interchange_versus_one_particle}, \path{R0417}, \path{thm_interchange}, in \path{B0167/Statements/Main.lean}, \path{B0167/Exclusion/UpperBound.lean}, \path{B0167/Verify.lean}, \path{P0053/Theorems.lean}
\item[\cref{thm:marginal}] \path{Statements.MarginalEntropyPermanentColouring}, \path{row_entropy_permanent}, \path{site_entropy_colouring}, \path{R0419}, \path{thm_marginal}, \path{thm_marginal_permanent}, \path{thm_marginal_colouring}, in \path{B0167/Statements/Main.lean}, \path{B0167/Permanent/RowEntropy.lean}, \path{B0167/Permanent/SiteEntropy.lean}, \path{B0167/Verify.lean}, \path{P0053/Theorems.lean}
\item[\cref{def:weight}] \path{IsWeight}, \path{laplacian}, \path{IsConnectedWeight}, \path{edgeEnergy}, \path{dirichletEigenvalue}, \path{truncatedProfile}, \path{minCount}, in \path{B0118/Statements/Main.lean}, \path{B0167/Statements/Main.lean}
\item[\cref{def:entropy}] \path{ent}, \path{logSobolevConstant}, \path{IsLaw}, \path{relEntropy}, \path{unifOn}, in \path{B0167/Statements/Main.lean}, \path{B0167/Subset/RandomSubset.lean}
\item[\cref{def:field}] \path{colourings}, \path{fieldLaw}, \path{fieldDirichletForm}, \path{exchangeConstant}, \path{interchangeConstant}, \path{oneParticleConstant}, in \path{B0167/Statements/Main.lean}
\item[\cref{lem:truncated}] \path{truncLog}, \path{truncWeight}, \path{truncatedEnergy}, \path{variance}, \path{variance_le_sum_mul_sq_sub}, \path{sum_mul_sq_sub_le_truncatedEnergy}, \path{variance_le_truncatedEnergy}, \path{truncWeight_le_add}, \path{truncatedEnergy_le}, \path{truncatedEnergy_ge_of_support}, \path{ent_sq_le_truncatedEnergy}, in \path{B0167/Entropy/Truncated.lean}, \path{B0167/Entropy/TruncatedBounds.lean}
\item[\cref{lem:walk}] \path{truncatedEnergy_uniform_le_profile}, \path{truncatedProfile_one_pos}, \path{truncatedProfile_mul_oneParticleConstant_le_one}, in \path{B0167/Profile/Functional.lean}, \path{B0167/Graph/RandomWalk.lean}
\item[\cref{prop:embedding}] \path{Pt}, \path{swapDefect}, \path{exists_embedding_swapDefect}, in \path{B0167/Subset/Radius.lean}, \path{B0167/Exclusion/Embedding.lean}
\item[\cref{prop:extension}] \path{IsTruncatedBound}, \path{isTruncatedBound_profile}, \path{exists_nonneg_extension}, in \path{B0167/Subset/Radius.lean}, \path{B0167/Exclusion/UpperBound.lean}, \path{B0167/Metric/Kirszbraun.lean}
\item[\cref{lem:linear}] \path{exchangeConstant_le_dirichletEigenvalue}, in \path{B0167/Exclusion/LinearTest.lean}
\item[\cref{lem:flat}] \path{exists_flat_test}, in \path{B0167/Graph/FlatTest.lean}
\item[\cref{prop:transport}] \path{transport_bound}, \path{sum_truncatedEnergy_unifOn_le}, \path{unifOn}, \path{transportCost}, \path{subsetSource}, \path{doubleLaw}, \path{matchingPlan}, \path{chainLaw}, \path{chainBlocks}, \path{scale}, \path{topLevel}, \path{chainKernel}, \path{chainKernel_spec}, \path{avgSub}, \path{radius}, \path{IsTruncatedBound}, \path{clusterKernel}, in \path{B0167/Subset/TransportMain.lean}, \path{B0167/Subset/RandomSubset.lean}, \path{B0167/Subset/ChainCoupling.lean}, \path{B0167/Subset/MatchingPlan.lean}, \path{B0167/Subset/Chain.lean}, \path{B0167/Subset/ChainTransport.lean}, \path{B0167/Subset/TransportScale.lean}, \path{B0167/Subset/SubsetAverage.lean}, \path{B0167/Subset/Radius.lean}, \path{B0167/Subset/Kernel.lean}
\item[\cref{thm:uniform}] \path{ent_le_profile_mul_dirichletForm}, \path{avgSub_sum_ent_le}, in \path{B0167/Exclusion/UpperBound.lean}
\item[\cref{lem:radii}] \path{exists_cluster_map}, \path{clusterKernel}, \path{sum_clusterKernel_mul_le}, \path{radius}, \path{radius_sq_bound}, \path{padded_of_isFirst}, \path{cell}, \path{cellDist}, \path{sum_sq_cellDist_sub_le}, in \path{B0167/Subset/Kernel.lean}, \path{B0167/Subset/Radius.lean}, \path{B0167/Subset/RadiusBound.lean}, \path{B0167/Subset/LocalBound.lean}, \path{B0167/Subset/Cells.lean}
\item[\cref{lem:matching}] \path{NestedBlocks}, \path{blockSum}, \path{matchingPlan}, \path{sourceMass}, \path{capacityMass}, \path{blockSum_sub_invariant}, \path{sum_matchingPlan_cost_le}, \path{levelDensity}, \path{blockFactor}, \path{levelExcess}, \path{capacity_step_le}, in \path{B0167/Subset/Matching.lean}, \path{B0167/Subset/MatchingPlan.lean}, \path{B0167/Subset/MatchingCost.lean}, \path{B0167/Subset/ChainBlocks.lean}, \path{B0167/Subset/Chain.lean}, \path{B0167/Subset/ChainCapacity.lean}
\item[\cref{lem:tails}] \path{card_superset_eq}, \path{prob_superset_le}, \path{avg_tail_le}, \path{weight_sum_le}, in \path{B0167/Subset/Tail.lean}, \path{B0167/Subset/WeightSum.lean}
\item[\cref{def:marginal}] \path{permanentLaw}, \path{rowMarginal}, \path{siteMarginal}, \path{condLaw}, in \path{B0167/Statements/Main.lean}
\item[\cref{lem:match}] \path{sum_abs_rowMarginal_restrictRow_sub_le}, \path{marginalDistance_block_le}, \path{IsRatioBounded}, \path{rowMarginal_block_le_row}, \path{rowMarginal_block_le_column}, \path{one_le_card_mul_rowMarginal_row}, \path{one_le_card_mul_rowMarginal_column}, \path{restrictRow}, \path{blockMatrix}, \path{sum_abs_mixture_le}, \path{one_le_mul_sum_min}, in \path{B0167/Permanent/Influence.lean}, \path{B0167/Permanent/SwapRatio.lean}, \path{B0167/Permanent/Block.lean}, \path{B0167/Permanent/Mixture.lean}
\item[\cref{prop:permanent}] \path{extremalValue_le_one}, \path{row_entropy_constant}, \path{entropyConstant_le_min}, \path{IsRowFeasible}, \path{extremalValue}, \path{IsRatioBounded}, in \path{B0167/Permanent/RowEntropy.lean}, \path{B0167/Permanent/Reduction.lean}, \path{B0167/Permanent/SwapRatio.lean}
\item[\cref{lem:elimination}] \path{kronReduction}, \path{isWeight_kronReduction}, \path{kronReduction_eq_zero}, \path{exists_nonneg_extension_kronReduction}, \path{kronReduction_le_of_subset}, \path{dirichletEnergy_eliminateList_congr}, \path{reducedWeight}, \path{dirichletEnergy_eq_edgeEnergy}, \path{truncatedProfile_reduced_le}, \path{isConnectedWeight_reducedWeight}, \path{dirichletEnergy}, \path{vertexElimination}, \path{eliminateList}, in \path{B0167/Field/Elimination.lean}, \path{B0167/Reduction/KronReduction.lean}, \path{B0167/Field/ReducedProfile.lean}, \path{B0167/Field/Connectivity.lean}, \path{B0118/Laplacian/Reduction.lean}
\item[\cref{prop:energy}] \path{bernoulliExpectation_weightedPairSum_le_two_mul}, \path{bernoulliExpectation_weightedPairSum_le}, \path{weightedPairSum_vertexElimination_le}, \path{sum_weightedVertexSum_vertexElimination_le}, \path{bernoulliExpectation}, \path{retentionWeight}, \path{fieldDefect_le_three_point}, \path{conditionalEnergy_le}, in \path{B0167/Reduction/EliminationExpectation.lean}, \path{B0167/Reduction/BernoulliExpectation.lean}, \path{B0167/Field/Retention.lean}, \path{B0167/Field/ThreePoint.lean}, \path{B0167/Field/ConditionalEnergy.lean}
\item[\cref{prop:reveal}] \path{ent_eq_sum_add_revealedPart}, \path{revealedPart}, \path{retentionProbability}, \path{jointWeight}, \path{retentionWeight}, \path{restrictCompl}, \path{classMass}, \path{fibre}, \path{revealedPart_le}, \path{twoStageWeight}, \path{sum_twoStageWeight}, \path{entropyConstant_le_min}, in \path{B0167/Field/Pinning.lean}, \path{B0167/Field/Retention.lean}, \path{B0167/Exclusion/Reveal.lean}, \path{B0167/Field/SiteRestriction.lean}, \path{B0167/Field/Sampling.lean}, \path{B0167/Permanent/RowEntropy.lean}
\end{itemize}
\end{small}

\end{document}